\documentclass[12pt,oneside,openany]{book}
\usepackage[paperwidth=6.5in,paperheight=9.5in,inner=.79in,outer=.79in,top=.91in,bottom=.89in,headheight=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,tikz,fancyhdr}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{AD4825}
\definecolor{navy}{HTML}{15334B}
\usepackage[colorlinks,allcolors=sea,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Ayu Tukimiya},pdftitle={Linear-Time Exact Uniform Sampling on Integer Fibers}}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}

\newcommand{\fig}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering #1\par\smallskip\raggedright\small\color{navy}\refstepcounter{figure}\textbf{Figure \thefigure.} #2\end{minipage}\par\medskip}
\newcommand{\tab}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.17}#1\par\smallskip\raggedright\refstepcounter{table}\textbf{Table \thetable.} #2\end{minipage}\par\medskip}
\newenvironment{steps}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}\hrule\medskip{\bfseries\color{sea}#1}\small\begin{enumerate}\setlength{\itemsep}{3pt}}{\end{enumerate}\hrule\end{minipage}\par\medskip}
\makeatletter
\newcommand{\partline}{}
\newcommand{\division}[2]{\clearpage\refstepcounter{part}\phantomsection
\addcontentsline{toc}{part}{Part #1. #2}\gdef\partline{{\color{sea}\large\bfseries Part #1\quad #2\par}\medskip\hrule\vspace{16pt}\global\let\partline\relax}}
\renewcommand{\@makechapterhead}[1]{{\parindent0pt\raggedright\partline
{\color{sea}\bfseries\@chapapp\ \thechapter\par}\medskip
{\huge\bfseries\color{navy}#1\par}\vspace{18pt}}}
\renewcommand*\l@part[2]{\par\vskip3pt{\noindent\color{sea}\bfseries #1\par}\nobreak}
\makeatother
\begin{document}
\raggedbottom
\thispagestyle{empty}
{\raggedright\color{navy}\huge\bfseries Linear-Time Exact Uniform\\Sampling on Integer Fibers\par}
\medskip\noindent{\large Ayu Tukimiya}\par\bigskip
{\small\noindent\textbf{Abstract.}
For a fixed integer matrix $A$ we give an exact uniform sampler for the finite nonempty fibers $\{x\in\N^m:Ax=b\}$. After finite preprocessing of $A$, the expected bit cost, including preparation for the particular right-hand side, is linear in the binary length of $b$. We choose free coordinates in order of increasing feasible maxima and split off bounded ranges. This gives boxes of uniformly positive acceptance probability even when the fiber degenerates. A two-sided test of binary prefixes reduces the expected number of fair bits to the entropy plus a constant depending on $A$. We extend the construction to fixed Presburger formulas and give a simpler sampler for totally unimodular systems.\par}
\par\medskip\noindent{\large\bfseries Contents}\par\smallskip
\begingroup\makeatletter\footnotesize\linespread{.94}\selectfont
\renewcommand*\l@chapter{\@dottedtocline{0}{0pt}{1.9em}}
\@starttoc{toc}\makeatother\endgroup
\division{I}{Results and applications}
\chapter{Introduction}

An experiment records the numbers of observations in $m$ categories. A published summary gives the total count and a few linear combinations of the frequencies. How much freedom is left in the original histogram? One way to study that question is to generate histograms consistent with the summary and calculate a statistic on each of them. The choice of a probability law on histograms is part of the question.

For an integer matrix $A$ with $m$ columns, write
\[
 \F_A(b)=\{x\in\N^m:Ax=b\}.
\]
We call this set the integer fiber at $b$. Our basic experiment assigns equal probability to each of its elements when the set is finite and nonempty. We study the cost of returning one complete vector of binary integers.

\section{The sampling question in algebraic statistics}

In a discrete exponential family the observation often reduces to a frequency vector $x$, and the sufficient statistic takes the form $Ax$. Fixing the statistic leaves precisely the fiber above. Diaconis and Sturmfels \cite{DS} used this representation to construct conditional sampling procedures for several statistical problems. In particular their discussion of the conditional volume test considers the distribution of a statistic when the table itself is uniform. Their ranking example fixes the first-order summary of rankings.

A distinction about the unit of observation matters here. Suppose $N$ labelled observations are assigned to categories. There are
\[
 \frac{N!}{x_1!\cdots x_m!}
\]
ordered data sets with histogram $x$. Uniformity on the ordered data sets therefore puts a factorial weight on the histogram. Uniformity on the histograms gives each vector mass $1/|\F_A(b)|$.

For instance, a two-by-two table with all margins equal to two has three possible values of its upper left cell. Uniform tables give probabilities $(1,1,1)/3$. Conditional independence sampling with fixed margins gives $(1,4,1)/6$. Even a single cell distinguishes these laws. The two laws coincide on binary fibers of fixed total because each factorial then equals one. Throughout this paper the target is uniform on the vectors that we specify. In particular a table sampler here should not be substituted for the conditional law in Fisher's exact test without checking the weights.

\section{A fixed model with changing data}

Consider histograms on $\{0,1,2,3,4\}$ for which the sample size, the sum and the sum of squares are recorded. The matrix is
\[
 A=\begin{pmatrix}
 1&1&1&1&1\\
 0&1&2&3&4\\
 0&1&4&9&16
 \end{pmatrix}.
\]
The three recorded numbers can change independently, subject to feasibility. If all observations take the same value, the fiber can collapse to a single point. Other summaries admit many completions. The algorithm uses the same finite collection of coefficient matrices in both cases.

For each fixed $A$ the input is a vector $b$ in signed binary representation. Write $L$ for its bit length including delimiters, with $L\ge1$. In the histogram example, on feasible inputs $L$ is of order $\log(N+2)$. A loop that takes one step for each observation can thus run for exponentially many steps in $L$.

There are two sources of difficulty. First, a fixed system may produce feasible regions with very different shapes as the summary changes. Second, the integer lattice can miss a thin part of the real region entirely. The first affects the success rate of rejection. The second affects whether it is safe to start rejection at all.

\section{The role of shape}

A common approach to a full-dimensional family of dilates is to surround the region by a box and sample a point of the box. Positive limiting volume often suffices for a uniform bound on the expected number of trials. Changing the ratios in $b$ can invalidate that argument.

Consider the three counts
\[
 x_1+x_2+x_3=N,\qquad x_1+x_2=s .
\]
If $s$ stays small as $N$ grows, a proposal for $x_1$ uniform on $[0,N]\cap\Z$ succeeds with probability $(s+1)/(N+1)$. The actual range ends at $s$. In higher dimensions even using each coordinate's actual range may fail. Two large coordinates may be nearly equal throughout the region. Sampling them independently discards almost all proposals.

Our procedure uses small coordinate ranges first. Once enough coordinates have been chosen, all remaining ones are affine functions of the chosen values. The order of selection controls the scale of every term in every such function. This observation leads to an inner box and an outer box with comparable numbers of points after the congruence conditions have been handled.

\section{Guide to the results}

Chapter 3 states the guarantees with their quantifiers. Chapter 4 gives the full sampling procedure, including an example where equal probabilities for the branches give the wrong answer. Chapters 5 and 6 describe models and finite computations. Readers interested in the basic sampler can go from Chapter 4 to Chapters 8--12. The extension to formulas is in Chapter 13. The proof of the sharper bound on random bits is in Appendix A.

\chapter{Related work}

\section{Conditional laws and local moves}

A Markov basis for $A$ supplies a finite list of integer moves connecting every nonempty fiber through nonnegative intermediate vectors. The fundamental theorem of Diaconis and Sturmfels \cite{DS} relates this property to generators of a toric ideal. The survey of Almendra-Hern\'{a}ndez, De Loera and Petrovi\'{c} \cite{update} describes the development of the method and several problems concerning the size and structure of move sets.

For a symmetric proposal and rejection at the boundary, the uniform law is stationary. The number of steps needed from a specified initial state is an additional question. Windisch \cite{Windisch} studies the limitations of a fixed move set under dilation. Our basic unit of work is the bit cost of obtaining a fresh independent output. There is no general conversion between a count of local transitions and this cost. Chapter 7 gives a simple example where counting transitions hides the cost of a global proposal.

\section{Conditional Poisson sampling and factorial weights}

Let $X_1,\ldots,X_m$ be independent Poisson counts with positive means $w_i$. Conditioning on a nonempty set $S$ of count vectors gives
\[
 \Pr(X=x\mid X\in S)
 =\frac{1}{Z_S(w)}\prod_{i=1}^m\frac{w_i^{x_i}}{x_i!},
 \qquad x\in S,
\]
where $Z_S(w)$ is the sum of the weights over $S$. For toric models, Mano and Takayama \cite{MT} use contiguity relations for hypergeometric functions to draw an exact sample on a fiber. Their sequential algorithm removes one observation at a time. For fixed model size and holonomic rank, the arithmetic operation count after initialization is linear in the total count $N$. The bit cost also depends on the sizes of the intermediate numbers.

Sandhu \cite[Theorem~2.1]{Sandhu} allows $S$ to be defined by a fixed Presburger formula, even when $S$ is infinite. For positive rational means, the algorithm approximates the log probability of the conditioning event to additive error $\varepsilon$ and samples the conditional law to total variation error $\varepsilon$. Every output satisfies the constraint. The worst-case bit cost is polynomial in the combined binary length of the parameters, means and tolerance. The degree may depend on the formula.

The distinction between the laws persists even at unit means. On the fiber $x_1+x_2=N$, the conditional Poisson law gives $X_1$ a binomial distribution with parameters $N$ and $1/2$. Our sampler gives each integer from $0$ to $N$ probability $1/(N+1)$. On binary vectors with unit means the two laws coincide. For any finite nonempty set defined by a fixed Presburger formula, Theorems~\ref{pres} and~\ref{fair} give exact uniform sampling in expected time linear in the binary parameter length, using at most $\log_2|S|+O(1)$ fair bits in expectation.

\section{Fixed dimension and fixed coefficients}

Lenstra \cite{Lenstra} proved that integer programming with a fixed number of variables is polynomial-time solvable. The coefficient matrix and the number of constraints may change in that theorem. Here even the list of left-hand sides remains fixed. This allows all the possible rational reconstruction maps to be computed in advance. Their denominators, ranks and the sizes of the multipliers become constants.

For a concrete comparison, change the histogram support from $\{0,\ldots,4\}$ to five arbitrary binary integers supplied with the summary. The dimension stays five. The denominators of a reconstruction from three pivot columns may now grow with the input. Our complexity bound cannot be applied uniformly across this family by treating those denominators as constants.

\section[Counting and sampling integer points]{Counting and sampling\,integer\,points}

Barvinok \cite{Barvinok} gave a polynomial-time algorithm for counting lattice points in polytopes of fixed dimension. Counting also permits exact generation. For example, bisect an integer coordinate interval and count the completions in each part. The ratio of the two counts determines how to split the probability mass. Pak \cite{Pak} studies exact uniform sampling with a counting oracle and gives a more efficient reduction using the structure of Barvinok's method.

These results cover polytopes of much greater input generality. A bound on the number of oracle calls does not specify the cost of each call in bits. Our comparison concerns the total cost after fixing the constraint matrix, including the computation that depends on this particular right-hand side. We make no claim about a lower bound for algorithms based on counting.

\section{Presburger sets and encoded words}

Integer points in fixed systems of inequalities are examples of Presburger sets. Quantifier elimination and semilinear descriptions are classical \cite{GS}. Woods \cite{Woods} relates their counting functions to piecewise quasi-polynomials and rational generating functions. A finite description of a counting function is a useful starting point. Evaluating a polynomial at a binary parameter, choosing an exact rank, and inverting cumulative counts are distinct computational operations.

Binary encodings give a second comparison. Bernardi and Gim\'{e}nez \cite{BG} give an expected linear bit algorithm for uniform words of prescribed length in a fixed regular language. Encoding $(x,b)$ together as a word makes the relation $Ax=b$ accessible to a finite automaton. In our experiment the bits on the $b$ tracks are prescribed at each position. Sampling a word given only its length allows those tracks to vary. Conditioning on an entire prescribed track by rejection can be expensive. For the language of pairs $(u,u)$ of binary words of length $k$, the chance of matching a specified second word is $2^{-k}$, even though the conditional sampling problem is trivial. This example explains why a direct appeal to a length-only theorem would require another argument.

\section{Two-way tables}

Arman, Gao and Wormald \cite{AGW} give an expected linear-time sampler in a sparse regime, with the total of the margins as size parameter. The result of OpenAI \cite{OpenAI} permits both dimensions of a two-way table to vary and gives expected polynomial bit complexity for arbitrary margins. In our setting the dimensions are fixed and the totals can be very large. The resulting constants may grow rapidly as the dimensions change.

\tab{\begin{tabular}{@{}p{.24\linewidth}p{.31\linewidth}p{.34\linewidth}@{}}
\toprule
Work & What may vary & Resource or output\\ \midrule
Barvinok & Polytope in fixed dimension & Polynomial bit time for counting\\
Pak & Polytope and oracle input & Exact sampling via counting calls\\
Arman et al. & Sparse table sizes & Expected linear time in the total\\
OpenAI & Both table sizes and margins & Expected polynomial bit time\\
This paper & Right-hand sides of fixed constraints & Expected linear bit time\\
\bottomrule\end{tabular}}{The size parameters differ across rows. The counting result supplies one route to sampling.}

\section{Fair bits}

For a finite distribution of entropy $H$ the expected number of independent fair bits needed for exact generation is at least $H$. The decision-tree theory of Knuth and Yao \cite{KY} also gives a general upper bound within two bits of entropy when a distribution is available in a suitable representation. Lumbroso \cite{Lumbroso} studies efficient generation on an integer interval. In a fiber problem even the cardinality of the output alphabet is implicit. Our additive constant is allowed to depend on the fixed system. The interest of the bound is its compatibility with the bit cost of constructing the distribution from the input.

\chapter{Main results}

\section{Model of computation}

All integers in the input and output use ordinary signed or unsigned binary notation, without redundant leading zeroes. For tuples we use a fixed unambiguous encoding of length comparable to the sum of the component lengths. For a vector $b$ of fixed length we may take
\[
 L=1+\sum_i\bigl(1+\lceil\log_2(1+|b_i|)\rceil\bigr).
\]
Costs include reading the input, forming the data for the trial, generating fair independent bits, checking proposals, and writing the vector. We count bit operations on binary strings. A constant number of linear scans of $O(L)$ bits costs $O(L)$. No instruction draws a uniform integer of arbitrary size at unit cost.

For precision, we allow a fixed number of binary work tapes with
independently movable heads. The number may depend on the fixed
matrix or formula. Reading or writing a bit and moving a head one
place each cost one operation. Tracks on one tape have fixed width,
so visiting all tracks of one cell costs a fixed number of operations.

In particular, a tuple supplied serially can be aligned by place
value within this budget. For example, encode a sign bit followed
by the magnitude bits, least significant first, replacing each bit
$b$ by $1b$ and closing each component with $00$. Zero has an empty
magnitude. In one pass copy each magnitude to its own work tape,
remember its sign and write one tally mark for each decoded bit,
including signs, plus one initial mark. This gives exactly $L$ marks.
Rewind the tapes and scan them in parallel for $L$ positions, reading
zero beyond each magnitude. For a negative component complement
these bits and add one with a single carry, starting at the low end.
The resulting columns are the signed binary representations modulo
$2^L$. The total number of head moves, reads and writes is $O(L)$
for fixed tuple size. A most-significant-first input needs only a
reverse traversal of each magnitude. The same tally can be scanned
a fixed number of times for wider work fields. This accounting
uses the independent heads also during input preparation.

Finite preprocessing may depend on the entire fixed matrix, or the entire formula in the logical version. This preprocessing is effective. Its cost is independent of the right-hand side. All subsequent input-dependent preparation is charged. Constants in the bounds below have no uniformity in the fixed structure unless stated separately.

\section{Integer fibers}

\begin{theorem}[Fixed integer matrix]\label{main}
For each fixed integer matrix $A$ there is an algorithm that classifies $\F_A(b)$ as empty, finite nonempty, or infinite in deterministic $O_A(L)$ bit time. In the finite nonempty case it returns an exactly uniform member in expected $O_A(L)$ bit time, including classification. It terminates almost surely.
\end{theorem}

Exact uniformity means that each feasible vector has probability precisely $1/|\F_A(b)|$. A point fiber requires no random bits once recognized. On an infinite fiber the classification is the entire output. A countably infinite set cannot carry an equal positive probability at every point.

If a total $N$ is included among the equations, each coordinate lies between zero and $N$ on feasible inputs and every right-hand side is bounded in absolute value by a fixed multiple of $N$. Hence $L=O_A(\log(N+2))$. This specialization makes no lower-bound assumption on individual coordinates, cell totals, or ratios.

\section{Inequalities and formulas}

\begin{theorem}[Fixed linear constraints]\label{ineq}
Fix integer matrices $A,H$ with the same number of columns. On input $b,h$, the set
\[
 \{x\in\Z^m:Ax=b,\ Hx\le h\}
\]
admits the classification and sampling guarantees of Theorem~\ref{main}, with constants depending on $A,H$.
\end{theorem}

The output coordinates may have either sign. In particular variable lower and upper bounds on fixed linear functions are allowed. The value of a bound may be encoded using as many bits as the rest of the input.

\begin{theorem}[Fixed Presburger formula]\label{pres}
Let $\varphi(x;t)$ be a fixed formula over the integers with addition, order, integer constants and quantifiers. On input the integer parameter tuple $t$, put $F_t=\{x:\varphi(x;t)\}$. Classification takes deterministic $O_\varphi(L)$ bit time. For finite nonempty $F_t$ an exactly uniform member can be generated in expected $O_\varphi(L)$ bit time.
\end{theorem}

For example the formula may require a completion by auxiliary counts, with several possible completions for the same $x$. The theorem counts each admissible output once in the probability law. Multiplying a variable by a variable parameter and taking a residue modulo a variable parameter are outside the stated syntax.

\section{Randomness and repeated draws}

\begin{theorem}[Fair-bit refinement]\label{fair}
In Theorems~\ref{main}--\ref{pres}, on a finite nonempty set $F$ the expected number of independent fair bits can be bounded by
\[
 \log_2 |F|+O(1)
\]
while retaining expected linear bit time. The additive constant depends only on the fixed structure.
\end{theorem}

The sampler of Chapter 4 has a simple version which reads an entire candidate at once. The refinement uses partial candidates, certifying both success and failure. Appendix A proves Theorem~\ref{fair} separately so the rest of the paper can be read without it.

\begin{corollary}\label{many}
For $k\ge1$, after a single deterministic preparation, $k$ independent outputs have total expected bit cost $O((k+1)L)$ and use at most $k\log_2|F|+O(k)$ fair bits in expectation.
\end{corollary}

\section{Optimality and its scope}

For an integral dilation parameter $N$, a positive-dimensional rational polytope often has on the order of $N^d$ lattice points along admissible dilations. Chapter 15 gives a precise version. In these families the sampler uses $d\log_2 N+O(1)$ bits of randomness and its expected bit time is order-optimal. Some other families have one feasible point for every parameter. No positive randomness lower bound in terms of input length alone holds on all instances.

An outcome of probability $1/3$ cannot be represented by a bounded-depth fair-bit tree. This is why our time bounds for exact generation are expectations.

\section{Formal verification in Lean}\label{sec:lean}

The \href{https://github.com/satoof2/linear-time-integer-fibers/tree/main/lean}{Lean 4 formalization}
proves Theorem~\ref{main} and the fair-bit bound of Theorem~\ref{fair}
for the same fixed-matrix sampler. The entry point is
\texttt{effective\_main} in the \texttt{LinearFiber.EffectiveFinal}
namespace. For each fixed $A$, the machine takes the ordinary binary
encoding of $b$. Its deterministic classification takes $O_A(L)$ bit
operations. On a finite nonempty fiber $F$, it halts almost surely and
writes each $x\in F$ with probability $1/|F|$. The expected time bound
includes converting the input, classifying the fiber, retrying rejected
proposals and writing the output.

The proof follows the machine on a stream of independent fair bits.
In particular, it counts the bits consumed by failed proposals as well
as by the successful one. The bound $\log_2 |F|+O_A(1)$ applies to
this total. The time bound concerns the independent-head model above.
The formalization does not verify extraction to a standalone executable.

Separate results cover the linear constraints of Theorem~\ref{ineq}
and the formulas of Theorem~\ref{pres}. For Corollary~\ref{many}, the
formalization gives a family of programs indexed by the number of
draws, with cost constants uniform in that number. The
\href{https://github.com/satoof2/linear-time-integer-fibers/blob/main/lean/README.md}{verification guide}
lists the declarations, their scope and the commands for checking them.

\chapter{The sampling algorithm}\label{alg}

This chapter follows the computation for a bounded nonempty real region
\[
 P=\{x\in\R^m:Ex=h,\ x\ge0\}.
\]
The real region can have no integer points. The preparation procedure determines whether this happens. Chapter~\ref{extend} supplies the preliminary steps for more general inputs.

We distinguish three tasks. First we build a list of boxes in coordinate spaces that can vary from one entry to the next. Second we assign binary strings to their points so that every feasible output has exactly one string. Third we sample a string and test it. Only the third task is repeated when a proposal fails.

\section{What to store before the first query}

The fixed matrix determines a finite list of linear algebra problems. During preparation for a particular right-hand side we may append equations $x_j=t_j$. For every subset of indices the left-hand sides of these equations are known in advance. Appending them in different orders produces equivalent systems. Use one canonical order for the stored matrices.

For each such system the following information suffices.
\begin{enumerate}
\item A list of square invertible subsystems obtained by making some coordinates zero and choosing independent equations. Store their inverse matrices and the tests for the remaining equations.
\item For every basis of coordinate functions on the homogeneous solution space, the affine map recovering the full vector from the basis coordinates and the right-hand side.
\item The dependence tests for subsets of coordinate functions, a common denominator $D$, and a bound $C$ on the absolute row sums of the free-coordinate part of every recovery map. Choose $D,C$ to be positive integers, with $C\ge1$.
\end{enumerate}
Storing the entire list is convenient for describing the cost. An implementation may compute a map only on its first use. Since there are finitely many of them, either convention gives the same asymptotic bound for fixed $E$.

\section{Getting the scales right}

Given $h$, evaluate the stored vertex candidates, discard those violating an equality or nonnegativity, and record
\[
 M_i=\max_{x\in P}x_i.
\]
Keep rational values until an integer endpoint is required. For example $M_i=7/3$ is evidence that $x_i$ cannot exceed two in an integer solution. Replacing $M_i$ by two in the real equations would change the polytope and hence the geometric argument.

The first illustrative region has three nonnegative entries subject to
\[
 x_1+x_2=N,\qquad x_2+x_3=s,\qquad 0<s<N .
\]
The maximum of $x_1$ is $N$ and the maxima of the other coordinates are $s$. Choosing $x_1$ from zero to its maximum loses a factor $(N+1)/(s+1)$ in the expected number of attempts. Choosing $x_2$ instead gives $x_1=N-x_2$ and $x_3=s-x_2$. Every value from zero to $s$ works.

The effect persists even with two truly free coordinates. Let
\[
 x_1+x_2+x_3=N,\qquad x_3+x_4=s.
\]
The projection to $(x_1,x_2)$ is a diagonal strip. Using $(x_3,x_1)$ turns the strip into a region with a large rectangular core. The change amounts to a choice of which variables to solve for.

\fig{\begin{tikzpicture}[scale=.83]
\foreach \a in {0,5.1}{
\begin{scope}[xshift=\a cm]
\draw[->](-.18,0)--(4.4,0);
\draw[->](0,-.18)--(0,4.32);
\end{scope}}
\draw[sea,dashed] (0,0) rectangle (4,4);
\filldraw[fill=sea!20,draw=sea,thick] (0,3)--(3,0)--(4,0)--(0,4)--cycle;
\foreach \i in {0,...,4}{\foreach \j in {0,...,4}{
\pgfmathtruncatemacro{\n}{\i+\j}
\ifnum\n>2\ifnum\n<5\fill[navy](\i,\j) circle(2pt);\fi\fi}}
\node[below] at (2,-.2){$x_1$};
\node[left] at (0,2){$x_2$};
\begin{scope}[xshift=5.1cm]
\draw[sea,dashed] (0,0) rectangle (4,1);
\filldraw[fill=sea!20,draw=sea,thick] (0,0)--(4,0)--(3,1)--(0,1)--cycle;
\foreach \i in {0,...,4}\fill[navy](\i,0) circle(2pt);
\foreach \i in {0,...,3}\fill[navy](\i,1) circle(2pt);
\node[below] at (2,-.2){$x_1$};
\node[left] at (0,2){$x_3$};
\node[navy] at (2.2,3.2){$N=4,\ s=1$};
\node[rust] at (2.2,2.3){$9/10$};
\end{scope}
\node[rust] at (1,1){$9/25$};
\end{tikzpicture}}{Two descriptions of the same nine solutions. The dashed rectangles show the candidate ranges before binary rounding. The axes have the same scale.}

\section{How to choose the free coordinates}

A coordinate is useful only if its value can vary independently of the coordinates already selected. To test this, pick any basis matrix $B$ for the real kernel of the current equations. The rows of $B$ are the coordinate functions restricted to that kernel. Keeping a coordinate exactly when its row increases rank gives a set of independent variables. The kernel need not come with an integer basis.

\begin{steps}{Procedure 1. Select coordinates}
\item Evaluate the vertex list for the current equations. Return an empty node if every candidate fails.
\item Compute all maxima $M_i$ and order the indices by increasing $M_i$, breaking ties by index.
\item Start with an empty list $S$. For each index in order, append it if its row increases the rank of $B_S$.
\item Look up the recovery map for the chosen list. Return $S$, its maxima, and the map.
\end{steps}

In the strip example take $0<s<N$ and use $x_1,x_3$ as an initial parametrization. The four rows of $B$ can be written
\[
 (1,0),\quad (-1,-1),\quad(0,1),\quad(0,-1).
\]
The scan considers indices $3,4,1,2$. Index 3 supplies one direction. Index 4 repeats that direction and is skipped. Index 1 supplies the second direction. Index 2 is already determined. The selected variables $u=x_3$ and $v=x_1$ give the reconstruction
\[
 (x_1,x_2,x_3,x_4)=(v,N-u-v,u,s-u).
\]
For each proposal it suffices to check $u+v\le N$ once the ranges are enforced. In particular the large variable $v$ does not enter the formula for the small variable $x_4$.

\section{Thin directions and leaves}

The constants used in the basic construction are
\[
 \delta=\frac1{2mC},\qquad K=\left\lceil D/\delta\right\rceil ,
\]
where we assume $m\ge1$. A system without coordinates is a single consistency test. At each node repeat Procedure 1 using all the equalities accumulated so far. A node with no free coordinates needs only one test on its unique candidate.

If a chosen coordinate has maximum less than $K$, fix its value in turn to each integer in its range. A resulting node can acquire new small coordinates. Recompute the maxima, even when several of the old bounds are still valid. The index chosen at a later stage may differ from the old ordering.

\fig{\begin{tikzpicture}[every node/.style={font=\small}, edge/.style={draw=sea,thick}]
\node[draw=navy,rounded corners,inner sep=5pt] (p) at (0,0) {$x_1+x_2+2x_3=5,\quad x_3+x_4=2$};
\foreach \j/\a/\b in {0/-3/5,1/0/3,2/3/1}{
\node[draw=sea,rounded corners] (u\j) at (\a,-1.45){$x_3=\j$};
\draw[edge] (p.south)--(u\j.north);
\node at (\a,-2.15){$x_1+x_2=\b$};
\pgfmathtruncatemacro{\l}{\b+1}
\node[below,text=rust] at (\a,-2.4){$\l$ points};}
\end{tikzpicture}}{One split of a small fiber. Each branch has an interval of possible first coordinates. We can stop at these intervals using a direct interval test.}

The figure gives an opportunity to check the output law by hand. The three branches have sizes six, four and two. If a branch were chosen with probability $1/3$ and a uniform point drawn within it, each point in the small branch would be three times as likely as each point in the large branch. The next procedures avoid this bias.

\begin{steps}{Procedure 2. Prepare a node}
\item Apply Procedure 1. Discard an empty node.
\item If $S$ is empty, retain a singleton exactly when the unique feasible real point is integral. Return.
\item If some $j\in S$ has $M_j<K$, choose the first such $j$. For each $t=0,\ldots,\lfloor M_j\rfloor$, call this procedure with $x_j=t$ appended. Return the combined list.
\item Test the residues of the recovery map as described below. If none is admissible, discard the node.
\item Otherwise retain the ranges $0\le y_j\le\lfloor M_j\rfloor$ for $j\in S$ and the affine recovery map.
\end{steps}

The code can stop earlier when it recognizes an interval or another elementary family with a known valid proposal. In the figure the three intervals are exactly such leaves. The general stopping rule based on $K$ is a conservative sufficient test. Implementing it literally can make small examples unnecessarily expensive.

\section{Testing integrality before starting a trial}

Write the reconstruction in the form
\[
 x=(g+Gy)/D
\]
with integer $g,G$. The vector $g$ depends on the right-hand side. The list of possible matrices $G$ is fixed. For each $r\in\{0,\ldots,D-1\}^{|S|}$ test
\[
 g+Gr\equiv0\pmod D
\]
componentwise. If a solution exists, all points of $r+D\Z^{|S|}$ reconstruct to integers. They can still fail nonnegativity.

For instance, let $2x_1+3x_2=b$ and choose $y=x_2$. Then $x_1=(b-3y)/2$. For $b=17$ only odd $y$ are valid. The possible $y$ are $1,3,5$. The corresponding values of $x_1$ are $7,4,1$. The simple sampler may propose every $y$ from zero to five and reject even values. The random-bit refinement proposes $y=1+2z$ and codes $z$ instead.

A congruence test alone need not certify feasibility. With $b=1$ the residue is still odd but the only candidate in $[0,\lfloor b/3\rfloor]$ is zero. The small-coordinate rule prevents this error. Chapter 10 proves why a successful residue test suffices once all chosen coordinates are large.

\section{Coding all leaves with words of one length}

Suppose there are $s$ retained leaves. For coordinate $j$ of leaf $i$ let $w_{ij}$ be its positive integer range size. Define
\[
 k_{ij}=\lceil\log_2 w_{ij}\rceil,\qquad
 e_i=\sum_j k_{ij},\qquad e=\max_i e_i .
\]
An interval of size one contributes zero bits. The empty sum for a singleton is zero. Put $h_0=\lceil\log_2 s\rceil$. A trial uses $h_0$ header bits followed by $e$ payload bits. We index leaves from zero. Within leaf $i$, the first $e-e_i$ payload bits must be zero. The remaining bits specify coordinates. The padding test gives a smaller leaf fewer ways to pass.

\tab{\begin{tabular}{@{}ccccc@{}}
\toprule
Header & Size & Required prefix & Allowed suffix & Valid words\\\midrule
00 & 6 & empty & 000 through 101 & 6\\
01 & 4 & 0 & 00 through 11 & 4\\
10 & 2 & 00 & 0 or 1 & 2\\
11 & --- & --- & --- & 0\\
\bottomrule\end{tabular}}{Coding the three intervals in Figure 4.2. The length is five bits. Each of the twelve feasible points has one of the 32 words.}

For example the word $01\,011$ selects $x_3=1$, passes the padding check and sets $x_1=3$. It yields the point $(3,0,1,1)$. The word $01\,111$ fails at the padding bit. The word $00\,110$ passes the header but selects six, outside the first interval. For this example the probability of accepting a trial is $12/32$. The probability that an accepted output belongs to the first branch is $6/12$.

\begin{steps}{Procedure 3. Draw from a prepared list}
\item If the list is empty, report emptiness. Otherwise compute $h_0,e$ and all field lengths once.
\item Read a uniform header. Restart at this step for an unused header.
\item Read the $e$ payload bits. Restart at Step 2 if any required padding bit is one.
\item Decode each coordinate field. Restart if a field exceeds the original upper endpoint.
\item Reconstruct the full vector. Restart on a failed integrality or sign test.
\item Return the reconstructed vector, including all coordinates fixed by branching.
\end{steps}

After a restart the procedure returns to the header. Repeating a failed payload inside the selected leaf until a successful payload appears would change the branch probabilities.

\section{The optional prefix test}

A second implementation uses the same idea of a common word length with two modifications. First split each leaf into residue classes and recode the integer coordinates within each class. Integrality is now automatic. Next read one high bit of every unfinished coordinate in a round. The remaining completions form a rectangular box. For any linear inequality its smallest and largest values on that box can be computed from its endpoints.

\fig{\begin{tikzpicture}[scale=.72]
\foreach \i in {0,...,7}{\foreach \j in {0,...,7}{
\pgfmathtruncatemacro{\n}{\i+\j}
\ifnum\n<8\fill[sea](\i,\j) circle(2pt);\else\fill[rust](\i,\j) circle(1.65pt);\fi}}
\draw[very thick,navy](-.35,7.35)--(7.35,-.35);
\draw[sea,very thick](-.32,-.32) rectangle (3.32,3.32);
\draw[rust,very thick](3.68,3.68) rectangle (7.32,7.32);
\draw[navy,dashed](-.32,3.68) rectangle (3.32,7.32);
\node[anchor=west,sea] at (8,1){accept all};
\node[anchor=west,rust] at (8,6.5){reject all};
\node[anchor=west,navy] at (8,4){refine};
\end{tikzpicture}}{Testing $u+v\le7$ on two three-bit fields. After one round the lower left square passes and the upper right fails. Each of the two other squares contains both outcomes.}

If the minimum already violates an inequality, restart immediately. If every maximum satisfies its inequality, fill in all remaining bits at once and return the decoded point. Otherwise perform another round. A successful trial still needs every bit to identify the point. Once all completions are known to work, it needs no further feasibility comparisons.

For example, two leading zeroes in Figure 4.3 put both coordinates between zero and three. Their sum is at most six, so four more bits can be read together. Two leading ones put the sum at least at eight, so no further bits of that trial are needed. The distinction between drawing the remaining bits and testing them one at a time is essential for the expected time estimate.

\section{A complete query with a congruence}

Here is a computation in which the coordinate order, a split, the residue test and the field lengths all affect the result. Use four nonnegative integer variables and take
\[
 2x+3y+5z=1025,\qquad z+w=2 .
\]
We keep the original order $x,y,z,w$ for ties. To keep the tree short we use the constants of the current recovery map at each node. This is safe because the inner-box and residue tests are local to a node, and the set of maps is finite. Appendix D develops this convention further.

\subsection*{First pass through the real region}

The maxima of $z$ and $w$ are both two. To maximize $x$ we may set $y=z=0$, giving $1025/2$. To maximize $y$ we set $x=z=0$, giving $1025/3$. Thus the first two coordinates considered by the scan are $z$ and $w$. Selecting $z$ makes $w$ dependent. The next coordinate is $y$. With the two selected coordinates the other two become
\[
 w=2-z,\qquad x=(1025-3y-5z)/2 .
\]
The absolute row sums of the recovery coefficients are bounded by four, and the denominator two works for this node. Hence one may use $\delta=1/32$ and $K=64$. Since $M_z=2$, there are three children. None of them needs to store a list of possible $y$ values.

\subsection*{Preparing the children}

In child $i$ put $z=i$ and $b_i=1025-5i$. Now $w=2-i$ is constant. The only free coordinate chosen is $y$, since $b_i/3$ is smaller than $b_i/2$. The coefficient bound two and denominator two give $K=32$. Every new maximum of the selected coordinate exceeds this threshold. The residue condition is
\[
 y\equiv b_i\pmod 2 .
\]
The numerator of $x$ decreases as $y$ increases, and nonnegativity of $x$ is equivalent to $y\le\lfloor b_i/3\rfloor$. In particular every $y$ with the right residue in this interval works.

\tab{\begin{tabular}{@{}ccccc@{}}
\toprule
$i$ & $b_i$ & $\lfloor b_i/3\rfloor$ & Parity of $y$ & Solutions\\\midrule
0 & 1025 & 341 & odd & 171\\
1 & 1020 & 340 & even & 171\\
2 & 1015 & 338 & odd & 169\\
\bottomrule
\end{tabular}}{The three leaves have a total of 511 outputs. The counts in the last column are for checking the example.}

\subsection*{A trial with the basic code}

The list has three entries, so we use a two-bit header. Each interval for $y$ requires nine bits. There is no zero padding beyond the header in this example. A complete trial can be written as
\[
 \underbrace{10}_{i=2}\ \underbrace{100000001}_{y=257}.
\]
The value is odd as required. The output is
\[
 (x,y,z,w)=(122,257,2,0)
\]
because $2\cdot122+3\cdot257+5\cdot2=1025$. Changing just the last bit gives an even $y$ and a noninteger $x$. That word fails. Changing the header to $11$ selects no child and also fails.

All $2^{11}$ words are equiprobable. Of these, 511 succeed. This gives a mean of $2048/511$ trials. It is possible to compute this number for the example because the three leaf counts are simple. The general algorithm can run without this information.

\subsection*{A trial after residue splitting}

Instead assign $y=2u+1$ to children zero and two, and $y=2u$ to child one. The three upper bounds on $u$ are $170,170,168$. Each fits in eight bits. With the same two-bit header there are $2^{10}$ words, and the same 511 outputs have unique successful words. The trial above can now be written as $10\,10000000$, giving $u=128$.

For child two, the first two bits $10$ of $u$ put it in $[128,191]$. The value 168 lies inside, so the test is unresolved. The third bit zero reduces the interval to $[128,159]$. Every completion is valid. The five remaining bits are drawn together to specify the particular output. In contrast a prefix $11$ puts $u$ in $[192,255]$, so the procedure may reject before spending the last six bits.

\fig{\begin{tikzpicture}[x=.033cm,y=.78cm]
\fill[sea!16] (0,0) rectangle (169,.52);
\fill[rust!14] (169,0) rectangle (256,.52);
\draw (0,0) rectangle (256,.52);
\draw[densely dashed] (169,-.25)--(169,2.6);
\draw[navy,very thick] (128,1.25)--(192,1.25);
\draw[sea,very thick] (128,2.2)--(160,2.2);
\draw[rust,very thick] (192,2.2)--(256,2.2);
\node[left] at (122,1.25){$10$};
\node[left,sea] at (122,2.2){$100$};
\node[above,rust] at (224,2.2){$11$};
\node[below] at (0,0){0};
\node[below] at (169,-.17){169};
\node[below] at (256,0){256};
\end{tikzpicture}}{Half-open intervals for the recoded third child. The first excluded value is 169. A prefix ending at 160 is fully admissible.}

The same prefix test applies to a collection of coupled inequalities. For example, on the three-bit square in Figure 4.3 a full proposal costs six bits. The first round decides 32 of the 64 full words. Of these, 16 pass and need their suffix to specify the output, while 16 fail and lose only the two bits read. The next round decides 16 more words, equally split between success and failure. The remaining 16 are decided at the last round, with 12 successes. There are 36 accepted words in total. The expected number of bits per output decreases from $384/36$ to
\[
 \frac{36\cdot6+16\cdot2+8\cdot4+4\cdot6}{36}
 =\frac{304}{36}.
\]
This calculation charges all the bits of the successful word. It charges only the inspected part of each failed word. Appendix A proves that the latter costs a bounded number of bits on average even as the field lengths tend to infinity.

\section{Implementation choices}

Keep the fixed matrix data separate from each prepared query. For a new $h$ recompute the maxima, the list of leaves, all input-dependent residues and the binary field lengths. Reuse this list for independent draws at the same $h$. No table of past outputs is needed.

For a singleton the zero-length code can be returned immediately. If there are several singleton leaves, draw a header and reject unused labels. If a dimension disappears only for one branch, the procedure still works because the field lengths belong to individual leaves. A common number of free coordinates across the leaves is unnecessary.

\chapter{Applications}

Throughout this chapter the list of categories, the support, or the underlying graph is fixed. Consequently, for feasible data with a recorded total $N$ and no larger auxiliary parameters, the expected bit cost per independent vector is $O(\log(N+2))$. The experiments in Chapter 6 address how much the hidden constants can vary.

\section{Two-way contingency tables}

Let $a_i,b_j$ be the prescribed row and column sums of an $r$ by $c$ table. Assume they are nonnegative and have the same total. For a complete table, every cell has maximum $M_{ij}=\min(a_i,b_j)$. Associate a vertex to each row and each column and an edge to each cell. Use $M_{ij}$ as its weight.

\begin{corollary}[Tree sampler]\label{tree}
Choose a maximum-weight spanning tree. Draw each entry outside the tree independently and uniformly from $\{0,\ldots,M_{ij}\}$. Recover the tree entries by successively eliminating leaves. Restart on a negative entry. Put $m=rc$ and $d=(r-1)(c-1)$. If $d>0$, each trial succeeds with probability at least $(6md)^{-d}$, uniformly in the margins. The output is exactly uniform.
\end{corollary}

The estimate is deliberately conservative. Its role is to cover tables with zero margins and arbitrary imbalances. The proof is given in Chapter~\ref{tu}. The input model differs from the sparse growing-size regime of \cite{AGW} and the unrestricted size regime of \cite{OpenAI}.

For a three-by-three example take row sums $(8,1,1)$ and column sums $(6,2,2)$. A possible tree consists of the first row and the first column. The four off-tree entries are bits. Of their sixteen patterns, nine have both lower row sums at most one. These nine all complete to nonnegative tables. The exact acceptance probability is $9/16$. Choosing the upper left two-by-two block as free instead gives $7\cdot3\cdot2\cdot2=84$ candidates for the same nine tables.

\fig{\begin{tikzpicture}[x=1.08cm,y=.92cm]
\foreach \i in {0,1,2}{
\foreach \j in {0,1,2}{
\draw[gray!60,dashed](0,-\i)--(5,-\j);}}
\foreach \i in {0,1,2}{\draw[sea,very thick](0,-\i)--(5,0);
\draw[sea,very thick](0,0)--(5,-\i);}
\foreach \i/\a/\b in {0/8/6,1/1/2,2/1/2}{
\fill[navy](0,-\i)circle(2.8pt)node[left=4pt]{$\a$};
\fill[navy](5,-\i)circle(2.8pt)node[right=4pt]{$\b$};}
\end{tikzpicture}}{The solid edges form the recovery tree. The four dashed edges carry independent trial values. Vertex labels are the margins.}

\section{Multiway tables and structural zeroes}

The no-three-way interaction model fixes the three sets of two-way margins of a three-way table \cite{update}. For fixed dimensions $I,J,K$ the operator taking the margins is fixed. Feasibility of the marginal summaries is a genuine part of the problem. Theorem~\ref{main} either detects an empty fiber or produces a table uniformly from its integer completions.

When $I=2$, put $U_{jk}=x_{1jk}+x_{2jk}$. The first layer has its own row and column sums and upper bounds $U_{jk}$. The second layer is then forced. This identifies the fiber with a capacitated transportation problem, provided the second-layer sums agree with the differences. Chapter~\ref{tu} applies to this reduction. For more layers Theorem~\ref{main} does not require any such identification.

A fixed list of forbidden cells can be deleted. Alternatively impose $x_{ijk}\le u_{ijk}$ and give forbidden cells a bound of zero. The matrix of upper bounds is fixed even when the set of zero bounds changes. This covers an input-dependent pattern of missing cells on a fixed array.

\section{Ranking data}

Diaconis and Sturmfels \cite{DS} study rankings summarized by the number of times each item occupies each position. Fix $p$ items. A histogram now has one coordinate $x_\sigma$ for each permutation $\sigma$ of the items. With $\sigma(j)$ denoting the item in position $j$, the summary is
\[
 t_{ij}=\sum_{\sigma:\,\sigma(j)=i}x_\sigma.
\]
For $p=4$ the integer vector has 24 entries, even though the observed summary has just 16 entries. Two data sets can have the same first-order summary and very different pairwise order preferences.

Theorem~\ref{main} gives uniform histograms at a given summary. A statistic such as the number of ballots placing item 1 ahead of item 2 may then be evaluated on each output. If the ballots are labelled, the histogram of a uniform ordered sample instead has multiplicities $N!/\prod_\sigma x_\sigma!$. Holding $p$ fixed is important even for writing the dense vector of $p!$ counts.

\section{Replicated designs}

In the counting-function approach to fractional factorial designs, a cell records the number of times a treatment combination occurs. Fontana and Pistone \cite{Fontana} describe generation with orthogonality restrictions using this representation. For fixed factors and levels, requiring each combination on a specified group of factors to appear equally often gives fixed linear equations on the counts.

For three two-level factors with strength two and $4q$ runs, index the eight cells by $v\in\{0,1\}^3$. Every sum over a pair of cells differing in one coordinate must equal $q$. A complete parametrization is
\[
 x_v=\begin{cases}
 k & \sum_i v_i\text{ even},\\
 q-k & \sum_i v_i\text{ odd},
 \end{cases}
 \qquad 0\le k\le q .
\]
Thus there are $q+1$ possible count vectors. Uniform generation reduces to one interval draw. The general result applies with additional fixed contrast equations even if one parameter no longer suffices. A uniform count vector gives a law on designs with labelled factors and levels. It does not identify designs equivalent under relabelling, nor does it weight them by their numbers of run orders.

\section{Histograms with prescribed moments}

For a fixed support $I\subset\Z$ consider
\[
 \sum_{i\in I}x_i=N,\quad \sum_{i\in I}ix_i=S,\quad
 \sum_{i\in I}i^2x_i=T.
\]
The general fixed-dimension approach of \cite{Pak} applies to this polytope. Here the support is fixed across queries. Every three-column determinant for indices $a<b<c$ equals $(b-a)(c-a)(c-b)$. The coefficients of the reconstruction may therefore be nonintegral even on small supports.

Return to $I=\{0,1,2,3,4\}$. Use $u=x_1,v=x_3$ to illustrate the arithmetic, and put
\[
 n=N-u-v,\qquad s=S-u-3v,\qquad t=T-u-9v .
\]
The other entries are
\[
 x_4=(t-2s)/8,\quad x_2=(4s-t)/4,\quad
 x_0=n-x_2-x_4.
\]
These formulas give a two-dimensional proposal with two divisibility checks. In a fixed-coordinate implementation we may use this proposal whenever its acceptance is satisfactory. The uniform theorem uses adaptive selection in general.

For $(N,S,T)=(10,1,3)$, the signed equations admit integer solutions and the real nonnegative equations are feasible. Nevertheless the integer fiber is empty. This example, analyzed in Appendix B, shows why testing a congruence without regard to the width of a section is insufficient.

\section{Network flows}

Fix a directed graph with incidence matrix $B$. An integer flow has net balances $Bx=b$ and capacities $\ell\le x\le u$. Feasibility and integrality of the associated polytope are classical consequences of the network matrix structure \cite{Schrijver}. Here we seek a uniform flow, including the choice of circulation around cycles.

Shift by $\ell$ and introduce one complementary slack on each arc. Write $z=x-\ell$ and $s=u-x$. The equalities are
\[
 Bz=b-B\ell,\qquad z+s=u-\ell,\qquad z,s\ge0.
\]
The new matrix is totally unimodular. Each flow has just one slack vector. The proposal of Chapter~\ref{tu} therefore has an acceptance bound depending only on the graph, even with capacities that differ by many orders of magnitude.

\section{Restricted partitions}

For fixed positive sizes $a_1,\ldots,a_m$, a choice of multiplicities has total $b$ when
\[
 \sum_i a_i x_i=b.
\]
With distinct sizes this is a partition into prescribed parts. The related generating function $\prod_i(1-z^{a_i})^{-1}$ records the number of choices at each total, an instance of the vector partition framework \cite{Woods}. Our output is the multiplicity vector. Expanding it into a list of summands could itself take order $b$ time.

For sizes $(2,3,5)$ draw $x_1,x_2$ in their bounding intervals, compute $b-2x_1-3x_2$, and test sign and divisibility by five. Small unattainable totals must be excluded before the first trial. Appendix B gives a cutoff for this small-total test for any fixed list of sizes.

\chapter{Numerical experiments}

\section{What was measured}

We report reproducible finite examples to separate three quantities. The proposal count is the number of candidate strings or coordinate tuples, depending on the procedure. The acceptance probability is the number of feasible vectors divided by that count when each vector has one valid proposal. The time per output includes the cost of rejected proposals. An implementation with a higher acceptance probability may nevertheless be slower when it has expensive preparation or checking.

The accompanying programs use integer arithmetic for feasibility and pseudorandom bits for the trials. Enumeration or dynamic programming supplies reference counts at the sizes shown. These counts are used for evaluation. The codes implement individual constructions and test cases, not a general implementation of the complete recursive procedure. In particular the time comparisons do not test the bit model of the fair-bit refinement.

\section{Coordinate selection in two-way tables}

Compare the upper left block of $(r-1)(c-1)$ cells with the non-tree edges from Corollary~\ref{tree}. The first three four-by-four cases below have the same margins on both axes. The last has row sums $(0,9,9,9)$ and column sums $(9,9,9,0)$. We keep the zero margins to expose the effect of the choice of coordinates.

\tab{\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Acceptance (\%)}&\multicolumn{2}{c}{Time ($\mu$s)}\\
Case &Fixed&Tree&Fixed&Tree\\\midrule
$(9,9,9,9)$&0.231&0.231&844&852\\
$(33,1,1,1)$&0.391&6.641&628&38\\
$(1,1,1,33)$&6.641&6.641&37&36\\
Zero margins&0.154&15.400&1339&19\\
\bottomrule\end{tabular}}{Acceptance from exact counts and estimated generation time per table. The estimate divides the measured time per attempt by the exact success probability. Preparation is excluded.}

The two middle rows differ by a relabelling. The number of feasible tables is invariant under that permutation. The dimensions of the fixed proposal box change. The tree rule removes this particular sensitivity to ordering. In the balanced case every coordinate has the same upper bound. Every tree leaves nine independent intervals of size ten and the same acceptance probability, about one success in 433 trials.

The largest ratio in the table occurs when some margins vanish. Removing zero rows and columns at the outset is another natural remedy. The factor of 100 in acceptance compares only the two stated rules. It does not measure the improvement over an implementation that already removes forced cells.

\section{A three-way example}

Use two identical reference layers of size three by three. In the interior family all entries are $n$. In the thin family the first row in each layer is replaced by ones, and in the degenerate family it is replaced by zeroes. Take the margins of these reference arrays as the input. The proposal uses four entries of the first layer and rounds each interval size up to a power of two. Each cell is bounded by the smaller of its capacity and the two incident sums.

\tab{\begin{tabular}{@{}lrrrr@{}}
\toprule
Family & Tables & Words & Exact (\%) & Trial (\%)\\\midrule
Interior &27,541&1,048,576&2.627&2.578\\
Thin &1,417&16,384&8.649&8.673\\
Degenerate &217&1,024&21.191&21.264\\
\bottomrule\end{tabular}}{Two-layer tables at $n=8$. The last column uses 100,000 attempts per row. The totals differ between families.}

The smaller fibers in the last two rows also have smaller candidate spaces. A thin direction is inexpensive if it is already represented by a short field in the chosen coordinates.

\section{Moments and replicated designs}

For the five-category histogram we used the fixed pivot columns $0,2,4$ and exact rational coordinate maxima. The tests of divisibility and sign were both retained.

\tab{\begin{tabular}{@{}lrrr@{}}
\toprule
$(N,S,T)$& Points & Acceptance & Hits in 10,000\\\midrule
$(10,20,60)$&3&$3/49$&593\\
$(20,40,120)$&14&$1/14$&734\\
$(10,0,0)$&1&1&10,000\\
$(10,1,1)$&1&$1/2$&5,038\\
$(10,20,61)$&0&0&0\\
$(10,20,41)$&0&0&0\\
\bottomrule\end{tabular}}{A fixed number of candidate tests, including tests on empty inputs. The production rule must establish nonemptiness before it repeats until success.}

For the binary design in Chapter 5, enumeration of all cells in $\{0,\ldots,q\}$ agreed with the parity description for $q=0,\ldots,4$. At $q=4$ we obtained 20,000 accepted vectors in 32,020 proposals using a three-bit field. Frequencies for $k=0,\ldots,4$ were $3984,3974,4042,4062,3938$. The theoretical acceptance is $5/8$. The enumeration checks the parametrization. The observed frequencies alone would not establish exactness.

\section{Dependence on the size of the right-hand side}

For parts $(2,3,5)$ we compared the elementary proposal with a dynamic program storing completion counts for every suffix of the list of parts and every remaining sum. The latter draws a uniform rank and scans multiplicities in increasing order to decode it.

\tab{\begin{tabular}{@{}rrrrr@{}}
\toprule
$b$ & Acceptance & Box ($\mu$s) & DP build (ms)& DP draw ($\mu$s)\\\midrule
100&.106113&7.31&.0128&1.48\\
1,000&.100601&7.29&.101&9.02\\
10,000&.100060&7.71&1.11&92.5\\
100,000&.100006&7.66&12.3&993\\
\bottomrule\end{tabular}}{Sample means for 1,000 box draws and 100 rank decodings per total. Building the suffix table is a separate operation.}

At the first total the rank decoder is faster per draw. The scan over possible multiplicities becomes expensive for larger totals. More elaborate data structures could change the comparison. The almost flat box timings cover integers that still fit in a small number of machine words. They cannot distinguish logarithmic from constant time on an asymptotic scale.

\chapter{Discussion}

\section{The cost of an independent restart}

Suppose the sampler at a nonempty query has one-trial acceptance probability $p$. One can turn a trial into a transition by keeping the current point on failure. If $\Pi$ is the matrix whose rows are uniform, the transition is
\[
 P=(1-p)I+p\Pi .
\]
Starting at a single point in a set of size $M$, the distance from uniform after $t$ steps is
\[
 (1-1/M)(1-p)^t .
\]
Indeed the first acceptance produces a uniform point independently of the initial one. The only residual dependence is the event of $t$ consecutive failures.

For a fixed matrix the number of trials needed to reduce this distance below a fixed tolerance is bounded uniformly in the query. A trial can replace every coordinate. A local update typically changes only a few entries by small amounts. These two step counts measure different operations. For exact sampling the first accepted trial is the appropriate stopping rule.

\section{Which constants matter?}

The trial bound involves geometric distortion, the density of admissible residues, the cost of padding and the number of branches. Their effects can be very different. In the two-way example the residue density is one. In a one-equation partition problem divisibility alone may discard a large fraction of pairs. In replicated designs the integer coordinates can often be parametrized directly.

It would be useful to obtain sharper dependence on rank and on the largest subdeterminant. An implementation may also choose among several valid boxes by comparing binary lengths. For repeated queries a small reduction in rejection can justify substantial preparation. For a single draw the choice can go the other way.

\section{Further questions}

How far can the matrix vary while the dependence on the right-hand side remains linear with useful constants? Can one identify a family in which varying the number of categories has polynomial cost for the present construction? The sparse and unrestricted results on two-way tables suggest comparing particular matrix families separately.

Another problem concerns conditional laws with factorial weights. Even inside one box, two feasible histograms can have vastly different probabilities. A uniform bound on the fraction of feasible proposals alone does not control the cost of a weighted rejection rule. Extending the fair-bit estimate to such laws would also require a way to decide probability comparisons efficiently.

\division{II}{Proofs}
\chapter{Geometry of a prepared query}\label{geom}

We now prove the statements of Part I. The construction will first be established for bounded nonnegative systems. Chapter~\ref{extend} removes this restriction. We keep the real relaxation and its integer points separate throughout.

\section{A reusable intermediate statement}

For a matrix $E$ with $m$ columns let
\[
 P(h)=\{x\in\R^m:Ex=h,\ x\ge0\},\qquad
 F(h)=P(h)\cap\Z^m.
\]
We shall use an integer box in its own coordinate space, together with an injective affine map into the output space. Different boxes may use different numbers of parameters. For any box, only those parameter values that pass the associated tests are retained. We call the surviving parameter values valid.

\begin{proposition}[Box representation]\label{box}
For fixed $E$ and bounded $P(h)$, one can construct in deterministic $O_E(L)$ bit time a list of at most $s_E$ boxes, with the following properties.
\begin{enumerate}
\item Each box is $\prod_{j=1}^{d_i}\{0,\ldots,w_{ij}-1\}$ with $w_{ij}\ge1$. A box with no coordinates consists of one empty tuple.
\item The map of each box is affine with a fixed rational linear part and an offset of bit length $O_E(L)$. Validity means the image is integral and nonnegative.
\item The images of the valid subsets give a disjoint partition of $F(h)$. Every retained box has a valid point.
\item In each box the valid fraction is at least a positive constant $\eta_E$.
\end{enumerate}
In particular, the list is empty precisely when $F(h)$ is empty.
\end{proposition}

The constants in this statement can be poor. The essential feature for the complexity analysis is that they do not depend on $h$. We prove the proposition at the end of Chapter 10. Its proof requires three facts. One can compute coordinate maxima using a finite list of maps. A suitable choice of the independent coordinates controls distortion. Congruences can be checked on the part of the region where all free ranges are sufficiently long.

\section{Feasibility of a bounded real system}

At any stage we have a system
\[
 Q=\{x\in\R^m:Gx=g,\ x\ge0\}
\]
obtained by adding equations $x_j=t_j$ to the original ones. Boundedness is inherited by intersections, including empty ones. Redundant rows are allowed. In computations we retain the right-hand sides of the redundant rows to test consistency.

\begin{lemma}[Vertex lists]\label{vertices}
For each possible $G$ there is a finite list of rational matrices $T$ such that the feasible vectors $Tg$ contain all vertices of $Q$. Each feasible candidate on the list is a vertex. If $Q$ is bounded, it is empty exactly when there are no feasible candidates. Otherwise each coordinate maximum is attained on the list.
\end{lemma}

\begin{proof}
At a point $x$ of $Q$ let $J$ consist of the indices with $x_j=0$. Stack the equations $Gx=g$ with $x_j=0$ for $j\in J$. If their combined rank is less than $m$, there is a nonzero vector $v$ annihilated by all their left-hand sides. Its coordinates on $J$ vanish. On each remaining coordinate $x_i>0$, so there exists $\epsilon>0$ such that both $x+\epsilon v$ and $x-\epsilon v$ are nonnegative. The two points still satisfy the equations and their midpoint is $x$. Thus $x$ is not extreme.

If the combined rank is $m$, the active equations have a unique common solution. In a convex decomposition of $x$, every summand with positive weight must have its coordinates in $J$ equal to zero. Each summand then satisfies the same full-rank system and equals $x$. This proves the converse.

To form the list, select every possible set of $m$ independent rows from the stack of $G$ and the identity. Invert the chosen square matrix and supply zero on the right of each selected identity row. This produces $Tg$ even if the remaining equations are inconsistent. Discard a candidate if it fails any equation or has a negative coordinate. The rank criterion proves the assertions about vertices.

For completeness, on a nonempty bounded $Q$ maximize one chosen coordinate and keep the face of maximizers. On that face maximize a second coordinate and continue until all coordinates have been fixed. The result is a single point. Each successive maximizer set is a face of the preceding set, so this point is a vertex of $Q$. Choosing each coordinate first in turn proves the last assertion.
\end{proof}

The preceding proof also handles a point cut out entirely by sign constraints. For example the equations $x_1+x_2=0$ and $x_3+x_4=b$ have a two-dimensional homogeneous kernel. For $b>0$ the real nonnegative slice is only one-dimensional. The vertex test will give $M_1=M_2=0$. Neither the rank used for testing candidate vertices nor the subsequent algorithm assumes that the real feasible region has the full dimension of the equality space.

\section{Bit costs of the lists}

\begin{lemma}[Fixed rational operations]\label{fixedops}
A fixed finite sequence of rational affine maps with fixed coefficients, comparisons, integer floors, and residues modulo fixed positive integers on integers of total length $L$ can be evaluated in $O(L)$ bit operations. Intermediate numerators have $O(L)$ bits and rational denominators can be chosen independently of the input.
\end{lemma}

\begin{proof}
For a single map, clear denominators by their fixed common multiple. The numerator is a fixed sum of fixed integer multiples of the arguments and a constant. Multiplication by a fixed integer can be done by a fixed number of shifts and additions. The sum grows in length by at most a constant. Comparisons can be reduced to sign tests after the same clearing of denominators.

For division by a positive constant $a$, scan an unsigned numerator from the most significant bit. If the remainder before a bit is $r$, the next remainder is determined by $2r$ plus the bit and at most one subtraction of $a$. Since $0\le r<a$, this uses a fixed number of operations per bit. For a negative numerator first divide the absolute value, then correct the sign and subtract one from the truncated quotient if the division was inexact. This implements floor division, including the convention that the remainder is nonnegative.

Composition through a fixed number of stages preserves all the bounds. No reduction of an input-dependent rational to lowest terms is necessary.
\end{proof}

There are only finitely many stacks $G$ because at most one equation per coordinate will be added. At a given node we evaluate a fixed list, test candidates, and compare their entries using Lemma~\ref{fixedops}. Even a quadratic sort of the $m$ maxima costs $O_E(L)$ bits of work. Sorting a number of keys that depends on $L$ would need a separate estimate.

\section{Coordinate functions on the kernel}

Let $V=\ker_{\R}G$ have dimension $d$ and let $\lambda_i(v)=v_i$ for $v\in V$. The $\lambda_i$ span the dual space $V^*$ because a vector whose coordinates all vanish is zero. In particular a maximal independent sublist has exactly $d$ elements.

Choose any basis sublist with indices $S$. A solution of $Gx=g$ is then uniquely determined by its entries $x_S=y$. To see existence for arbitrary real $y$, fix one solution $x^0$. The map $v\mapsto v_S$ from $V$ to $\R^d$ is injective by the dual-basis property, hence surjective by dimension. Add the unique $v$ with $v_S=y-x^0_S$. Nonnegativity is a subsequent test.

The equality solution thus has a map
\[
 x=u(g)+Cy,\qquad C_{S,\cdot}=I_d,\quad u_S(g)=0 .
\]
Here $C$ denotes a matrix. We use $C_*$ below for the scalar bound denoted by $C$ in Chapter 4. The map is rational because we can select independent rows of $G$ and append the coordinate equations. The resulting square system has a fixed invertible integer matrix. Its inverse supplies the coefficients. The map is needed only on consistent right-hand sides.

\chapter{Choosing coordinates across scales}

\section{The selection rule}

For a nonempty bounded node write $M_i=\max_Q x_i$. Order the coordinates by increasing $M_i$ and take the first possible independent sublist as in Procedure 1. The following implication relates a property of the linear space to a property of the particular right-hand side.

\begin{lemma}[Order of dependence]\label{order}
In the recovery map determined by this rule,
\[
 C_{ij}\ne0\quad\Longrightarrow\quad M_j\le M_i
 \qquad(j\in S).
\]
Here and below columns of $C$ are labelled by their original coordinate indices.
\end{lemma}

\begin{proof}
For $i\in S$, the row of $C$ is the coordinate row for $i$, and there is nothing to check. For $i\notin S$, look at the moment the scan reaches $i$. The restriction $\lambda_i$ belongs to the span of the functions already selected. Hence
\[
 \lambda_i=\sum_{j\in S_{\rm old}}\gamma_j\lambda_j,
\]
where $S_{\rm old}$ consists of the earlier selections. This includes the zero functional and the empty sum. Extend the coefficient list by zero on all later selections.

Now take differences of solutions in the recovery map. As the differences range over $V$ we obtain
$\lambda_i=\sum_{j\in S}C_{ij}\lambda_j$.
Expressions in the selected dual basis are unique. The coefficients at later indices must therefore vanish. Every earlier index has maximum at most $M_i$, including the possibility of equality.
\end{proof}

One cannot infer this implication just from a bound on the entries of $C$. A coefficient of absolute value one can transmit the full length of a very long interval into a coordinate that can tolerate little change. The ordering prevents that situation by assigning zero to such a coefficient.

\section{One point with simultaneous slack}

The following construction uses $m$ maximizers, which need not be distinct. It works even for a node in which several coordinates vanish everywhere.

\begin{lemma}[Center]\label{center}
There is a point $p\in Q$ such that
\[
 M_i/m\le p_i\le M_i \qquad(1\le i\le m).
\]
\end{lemma}
\begin{proof}
For each $i$ choose $v^{(i)}$ attaining $M_i$. Take $p=m^{-1}\sum_i v^{(i)}$. Convexity gives $p\in Q$. In its $i$th coordinate one summand is $M_i$ and all the others are nonnegative. This proves the lower bound. The upper bound is the definition of $M_i$.
\end{proof}

For the strip of Chapter 4 with $N=4,s=1$, the four maximizers can be chosen as
\[
 (4,0,0,1),\quad(0,4,0,1),\quad
 (0,3,1,0),\quad(4,0,0,1).
\]
Their mean has $p_3=1/4$ even though three of the four chosen vertices lie on the face $x_3=0$. The construction aims only for simultaneous lower bounds. A centroid with respect to volume would be more expensive and would require a convention when the dimension changes.

\section{An inner box}

Fix $C_*\ge1$ bounding $\sum_{j\in S}|C_{ij}|$ for every row of every recovery map for every possible stack. Such a constant exists by the finiteness established in Chapter 8. Set $\delta=1/(2mC_*)$ and put
\[
 B_{\rm in}=\prod_{j\in S}
 [p_j-\delta M_j,p_j+\delta M_j].
\]
The outer real box is $B_{\rm out}=\prod_{j\in S}[0,M_j]$. The dimensions may include zero-width intervals.

\begin{lemma}[Containment]\label{inner}
Every $y$ of the inner box recovers a point of $Q$. Consequently
\[
 B_{\rm in}\subseteq \{x_S:x\in Q\}\subseteq B_{\rm out}.
\]
\end{lemma}
\begin{proof}
The recovery map always satisfies the equations. For each $i$,
\begin{align*}
 |x_i-p_i|
 &\le \sum_{j\in S}|C_{ij}|\,|y_j-p_j|\\
 &\le \delta\sum_{j\in S}|C_{ij}|M_j\\
 &\le \delta C_* M_i=M_i/(2m).
\end{align*}
The third inequality uses Lemma~\ref{order} for each nonzero term separately. When $M_i=0$, every term vanishes and the recovered coordinate is exactly zero. Otherwise $x_i\ge M_i/(2m)$ by Lemma~\ref{center}. This proves nonnegativity. Projection of any point of $Q$ necessarily belongs to the outer box.
\end{proof}

\fig{\begin{tikzpicture}[x=.93cm,y=.93cm]
\draw[navy,thick] (0,0) rectangle (7,3);
\filldraw[fill=sea!13,draw=sea,thick](0,0)--(7,0)--(4,3)--(0,3)--cycle;
\draw[rust,very thick] (1.5,1) rectangle (3.5,2);
\fill[rust](2.5,1.5)circle(2pt) node[right]{$p_S$};
\node at (5.95,2.3){outer};
\node[sea] at (2.3,.48){feasible projection};
\end{tikzpicture}}{The outer box supports proposals. The inner rectangle illustrates the region used to count guaranteed successes. Its location need never be computed by the sampler.}

\section{Why an argument about volume stops here}

When all $M_j$ are positive the ratio of the real volumes of the boxes is $(2\delta)^d$. The ratio alone does not guarantee even one integer point. A feasible point with integral free coordinates must also give integral values for the recovered coordinates. Moreover an interval of positive length can lie strictly between two integers.

These problems have different remedies. Congruences restrict the allowable integer parameters to a fixed collection of residue classes. Short coordinate intervals are split off before the interior estimate is used. In particular, we shall never round the center $p$ independently in all its coordinates. Such rounding need not preserve any of the equations.

There is a useful special case. When $M_j=0$ for a selected coordinate, all real solutions in $Q$ satisfy $x_j=0$. Appending precisely this equation changes nothing in $Q$ and reduces the dimension of the equality space. Thus the same operation handles an actual dimension drop and a narrow positive interval that contains a single integer.

\chapter{Thin fibers and congruences}

\section{Finite branching}

Choose a common positive denominator $D$ for all recovery maps, including their dependence on the right-hand side. Use $K=\lceil D/\delta\rceil$. At a node of positive equality-space dimension, split on a selected $j$ with $M_j<K$, if there is one. The possible values are the integers $t$ from zero through $\lfloor M_j\rfloor$.

\begin{lemma}[Disjointness and depth]\label{branches}
The integer solutions of a split node are partitioned by its children. A branch has at most $\dim\ker E$ splits. There are at most $K^{\dim\ker E}$ terminal nodes when the root is included as a leaf in the absence of splits.
\end{lemma}
\begin{proof}
Each integer point has exactly one value of $x_j$ in the given range. Appending its value leaves it feasible. Points in different children have different values in that coordinate. This proves both coverage and disjointness.

The function $\lambda_j$ is a member of an independent list on the current kernel. In particular it is nonzero there. Its kernel within that space has codimension one. Appending $x_j=t$ therefore lowers the homogeneous dimension by one, whether or not the new real region is empty. There are at most $K$ children because $K$ is an integer and $M_j<K$. The depth and leaf bounds follow by induction.
\end{proof}

The same estimate works when only one integer is available at several successive splits. In a chain of such nodes the rank increases at each step. A coordinate already fixed has zero restriction on the new kernel, so it cannot be selected again. Each new right-hand side contains the original input and a bounded number of integers less than $K$.

\section{Admissible residues}

At a node with no remaining short free coordinates write the reconstruction as
\[
 x_i=\frac{g_i'+\sum_{j\in S}G'_{ij}y_j}{D}.
\]
The numerator offsets are integers computed by a fixed linear map of the current right-hand side. Let
\[
 \mathcal R=\{r\in\{0,\ldots,D-1\}^{S}:
                       g'+G'r\equiv0\pmod D\}.
\]
A modulus of one gives just the all-zero residue vector.

\begin{lemma}\label{res}
For integral $y$, the recovered vector is integral exactly when $y$ reduces modulo $D$ to a member of $\mathcal R$. The set $\mathcal R$ can be computed in $O_E(L)$ bit time.
\end{lemma}
\begin{proof}
Write $y=r+Dz$ by coordinatewise division. The reconstructed vector is $(g'+G'r)/D+G'z$. The second term is an integer vector. The first is integral if and only if every component of its numerator is divisible by $D$. For the cost, compute $g'$ modulo $D$ and inspect all $D^{|S|}$ possible residues. This number is a fixed constant, as are the coefficients of the residual test.
\end{proof}

The computation can instead store the admissible lists indexed by the vector $g'\bmod D$. This trades a large constant amount of storage for a shorter query. The theorem permits either implementation.

\section{From a congruence to an integer point}

\begin{lemma}[Interval count]\label{int}
For $a\in\R$, $\ell\ge0$, and $r\in\Z$, the interval $[a,a+\ell]$ contains at least $\lfloor\ell/D\rfloor$ elements of $r+D\Z$.
\end{lemma}
\begin{proof}
Subtract $r$ and divide by $D$. If the rescaled length is $u$ and the left endpoint is $v$, the integers starting at $\lceil v\rceil$ and ending at $\lceil v\rceil+\lfloor u\rfloor-1$ all lie in the interval. The list is empty when $\lfloor u\rfloor=0$.
\end{proof}

\begin{lemma}[A positive fraction]\label{fraction}
Suppose $d=|S|>0$ and $M_j\ge K$ for all $j\in S$. The node has integer points if and only if $\mathcal R$ is nonempty. In that case the fraction of valid integer points in the outer box is at least
\[
 \left(\frac{\delta}{2D}\right)^d .
\]
\end{lemma}
\begin{proof}
Necessity follows from Lemma~\ref{res}. For sufficiency choose one $r\in\mathcal R$. The inner interval for $j$ has length $2\delta M_j$. Lemma~\ref{int} supplies at least
\[
 \left\lfloor\frac{2\delta M_j}{D}\right\rfloor
 \ \ge\ \frac{\delta M_j}{D}
\]
values with the specified residue. Indeed $\delta M_j/D\ge1$, and $\lfloor 2v\rfloor\ge v$ for $v\ge1$.

Every combination of these one-dimensional choices lies in the inner box. By Lemma~\ref{inner} its image is nonnegative, and by the chosen residue it is integral. Distinct choices give distinct images because the entries at $S$ recover all the chosen values. The number of valid choices is at least $\prod_j(\delta M_j/D)$.

The integer outer box has size $\prod_j(\lfloor M_j\rfloor+1)$. Each factor is at most $2M_j$ because $M_j\ge1$. Division gives the asserted fraction. In particular the lower bound counts a nonempty set of choices.
\end{proof}

\section{Completing the representation}

\begin{proof}[Proof of Proposition~\ref{box}]
Construct the tree by Procedure 2. Empty real nodes contribute nothing. For a zero-dimensional equality space the unique real candidate, if feasible, is checked for integrality. Retain its empty tuple if the test succeeds. Its valid fraction is one.

Every other terminal node has all selected maxima at least $K$. Lemma~\ref{fraction} permits us to discard exactly those with no admissible residue. Take the integer outer box of each retained node. Its map is injective and its valid images are exactly the node's solutions. Lemma~\ref{branches} gives disjointness across leaves and the bound on the size of the list. With $d_0=\dim\ker E$, one can use
\[
 s_E=K^{d_0},\qquad \eta_E=(\delta/(2D))^{d_0}.
\]
The conventions for a system with no variables are $s_E=\eta_E=1$.

The fixed list of vertex maps and the rank tests handle each node by Lemmas~\ref{vertices} and \ref{fixedops}. Offsets and integer endpoints have $O_E(L)$ bits. Lemma~\ref{res} includes the cost of the integral test. The number of nodes is bounded by the fixed sum $1+K+\cdots+K^{d_0}$. This proves the stated deterministic cost, including the empty case.
\end{proof}

The proof above never estimates the size of a box by multiplying its input-dependent widths in the implementation. Products appear only in the analysis. In Chapter 11 the corresponding sampling operation will use additions of binary field lengths.

\chapter{A uniform acceptance bound}

The box representation separates geometry from sampling. We give the sampling argument in a slightly more general form so it can be used again after taking projections and Boolean combinations in Chapter~\ref{extend}.

\section{Combining disjoint pieces}

Let $F$ be a finite nonempty set. Suppose it is represented by $s$ boxes, with at most $d_0$ coordinates per box. Each box has a validity test and an output map injective on valid tuples. Assume that the valid images are disjoint and exhaust $F$. For the moment write $W_i$ for the number of tuples in box $i$ and $f_i$ for the number passing its test. Assume
\[
 W_i\le C_0 |F| \quad\text{for every }i .
\]
The stronger bound $W_i\le f_i/\eta_E$ from Proposition~\ref{box} implies this with $C_0=1/\eta_E$. The weaker form allows a subsequent subdivision whose individual pieces may be empty.

An interval of integer length $w$ has a field of $k=\lceil\log_2 w\rceil$ bits. For $w=1$ this is the empty field. In all cases
\[
 w\le 2^k<2w.
\]
The binary expansion of a box replaces its sides by the padded sizes $2^k$. Assign invalid status to all new points outside the original box.

\begin{lemma}[Padding]\label{pad}
The common-length encoding of Procedure 3 has length $q$ satisfying
\[
 |F|\le 2^q\le 2^{d_0+1}s C_0|F|.
\]
Exactly $|F|$ words are valid and each point has one valid word.
\end{lemma}

\begin{proof}
For each box put $e_i=\sum_j k_{ij}$ and $e=\max_i e_i$. The first $h_0=\lceil\log_2 s\rceil$ bits of a word of length $q=h_0+e$ are the index of one box. An out-of-range header is invalid. For each valid header the first $e-e_i$ payload bits are prescribed zeroes. The remaining $e_i$ bits range freely over the binary expansion of that box. This gives exactly one word per expanded tuple within the box. The validity condition returns to the original box and discards the infeasible tuples.

For every output in $F$, disjointness gives exactly one box containing a valid preimage, and injectivity gives exactly one such preimage within it. The coding above therefore gives exactly one valid word for the output. In particular $2^q\ge |F|$.

For the upper bound, use $2^{e_i}\le 2^{d_0} W_i$ for each box and $2^{h_0}\le2s$. Then
\[
 2^q=2^{h_0}\max_i 2^{e_i}
 \le 2s\,2^{d_0}\max_i W_i
 \le 2^{d_0+1}s C_0|F|.
\]
The argument covers $e=0$, $s=1$, and all mixtures of positive- and zero-dimensional boxes.
\end{proof}

\section{Acceptance and stopping}

\begin{proposition}\label{success}
One trial succeeds with probability
\[
 p=|F|\,2^{-q}\ge (2^{d_0+1}s C_0)^{-1}.
\]
With fresh independent bits on each restart the output law is uniform. The number $J$ of trials has mean $1/p$ and $\Pr(J>j)=(1-p)^j$ for integers $j\ge0$.
\end{proposition}

\begin{proof}
A length-$q$ word has probability $2^{-q}$. By Lemma~\ref{pad}, exactly $|F|$ words succeed, and for each $x\in F$ a single word yields $x$. Thus a failure has probability $1-p$ regardless of preceding failures. Independence gives the displayed tail probability. It tends to zero, and summation of the tail yields $\E J=1/p$.

For any particular $x$, partition according to the number of failures before success. The probability of output $x$ is
\[
 \sum_{j=0}^\infty (1-p)^j2^{-q}
 =2^{-q}/p=1/|F|.
\]
The same formula covers immediate success, with only the first term nonzero when $p=1$.
\end{proof}

This calculation clarifies why a small box can use so many padding bits. The probability of reaching its fields may be small but the denominator of a valid word is identical across boxes. An output in a small piece deserves the same probability as any other particular output. The total probability assigned to that piece must scale with its number of valid tuples.

\section{An alternative layout for many leaves}

The header bound can be pessimistic when there are many small leaves and a single large one. An alternative is to place disjoint intervals of lengths $2^{e_i}$ consecutively in a larger interval. Let $W=\sum_i2^{e_i}$ and $q'=\lceil\log_2 W\rceil$. Read $q'$ bits. Discard ranks at least $W$. Locate the unique interval containing the rank and subtract its left endpoint. The difference is an $e_i$-bit candidate in the selected box, including leading zeroes when necessary.

\begin{proposition}\label{compact}
Suppose that $W_i\le f_i/\eta$ for each original box, with $\eta>0$. The alternative layout has success probability at least $\eta/2^{d_0+1}$.
\end{proposition}
\begin{proof}
A rank corresponding to a valid tuple has a unique box and offset. Conversely every output has a unique such rank. The total expanded length satisfies
\[
 W\le 2^{d_0}\sum_i W_i
 \le 2^{d_0}\eta^{-1}\sum_i f_i
 =2^{d_0}\eta^{-1}|F|.
\]
Since $2^{q'}<2W$, the assertion follows by dividing $|F|$ by $2^{q'}$.
\end{proof}

The sum $W$ consists of a bounded number of powers of two, so the rank layout can be built by shifts and additions in linear time. It removes the explicit factor $s$ in the success bound. It does not remove the work needed to find the leaves. Appendix A uses the header version because its fields can be tested without first reading the entire rank.

\section{Reliability of finite truncations}

For the prepared query let $p_0$ be any valid positive lower bound on $p$. For $0<\varepsilon<1$, a run of
\[
 J_0=\left\lceil p_0^{-1}\log(1/\varepsilon)\right\rceil
\]
trials has failure probability at most $\exp(-p_0J_0)\le\varepsilon$. Here the logarithm is natural. Conditional on success within the cap, the output remains exactly uniform because the probability of each output on trial $j$ is the same. Reporting failure at the cap preserves that interpretation. Replacing failure with an arbitrary feasible point instead produces a distribution at total variation distance at most $\varepsilon$ from uniform, provided that point is available. The exact sampler analyzed in this paper uses no cap.

\chapter{Exactness and bit complexity}

\section{Representing a prepared query}

For each retained box store the offsets in the affine recovery map, its index in the fixed coefficient list, the interval endpoints and field lengths, and the values fixed on the path from the root. The number of such records is bounded in terms of $E$. Every endpoint is the floor of a fixed rational linear combination of the node data. By Lemma~\ref{fixedops} each uses $O_E(L)$ bits. Offsets satisfy the same estimate.

To compute $k=\lceil\log_2 w\rceil$, count the bits of $w-1$, assigning length zero to zero. A scan with an incrementing binary counter takes linear total time: over $n$ increments the successive counter positions change at most $n,\lfloor n/2\rfloor,\lfloor n/4\rfloor,\ldots$ times, up to a constant for initialization. The total is bounded by $2n+O(1)$. Alternatively one can keep lengths in unary because their sum is $O_E(L)$. This also permits linear scans for padding and field extraction.

\subsection*{Comparing field lengths on parallel tracks}

Here is a way to compute the exact padding count when field lengths
are stored as runs of ones starting at a common origin on parallel
tracks. We restrict this observation to the retained leaves of one
bounded root in Proposition~\ref{box} with at least one retained leaf.
The general padding
lemma only requires comparison of the totals $e_i$.

The order of alignment matters. Consider, in variable order
$(x,u,y,z,w,v)$, the fixed system
\[
 x+u=1,\qquad x+y+z=K,\qquad w+v=N,
\]
where $K\ge2$ is the branching threshold of this matrix and $N>K$.
Break ties by index and split on the first selected short coordinate.
The root splits on $x$. At $x=0$ the selected coordinates are $y,w$,
with maxima $K,N$. At $x=1$ they have maxima $K-1,N$, so we split
again on $y$. Each resulting leaf has only $w$ selected. These
descriptions follow by taking the first independent coordinate in
each remaining pair. Every leaf contains an integer point.
Write $\ell(t)=\lceil\log_2(1+\lfloor t\rfloor)\rceil$.
Here $K$ is fixed before varying $N$ and the root kernel has dimension three.
Appending zeroes to the field lists gives
$(\ell(K),\ell(N))$ and $(\ell(N),0)$, up to trailing zeroes.
Summing column maxima overestimates the maximum row sum by
$\ell(N)-\ell(K)$, which is unbounded.

Instead, list the selected fields in \emph{decreasing} order of
maximum and append zeroes to length $d=\dim\ker E$.
We claim that entries in any one column differ by at most a
computable constant depending only on $E$.

First, in a nonempty child obtained by fixing $x_j=t$, every maximum
drops by at most $B_E$ for some fixed $B_E$. Indeed, project the
parent polytope onto $(x_j,x_i)$ for $i\ne j$. Eliminating the other
variables gives finitely many inequalities with fixed left sides:
at each elimination pair each lower bound with each upper bound and
retain constraints independent of the eliminated variable.
On the feasible interval of $x_j$, the largest possible $x_i$ is
the minimum of the resulting affine upper bounds. There is at least
one such bound by boundedness. This minimum is Lipschitz with constant
at most the largest absolute slope. The interval has length less
than $K$. For $i=j$ the drop is at most $K$ directly. There are
only finitely many node matrices, so the bound is uniform.

Next, temporarily keep the parent's maxima as weights when selecting
in the child. For any threshold $s\ge K$, the number of selected
weights greater than $s$ in the parent is
\[
 \dim V-\dim\operatorname{span}\{\lambda_i:M_i\le s\},
 \qquad V=\ker_{\R}G .
\]
Indeed, greedy selection has taken a basis of this span by the time
it passes $s$. Restriction to $V\cap\ker\lambda_j$ lowers both
dimensions by one, since $\lambda_j$ is nonzero and belongs to
the displayed span. Thus the decreasing lists of selected maxima,
padded by zeroes, agree above $K$ and differ entrywise by at most
$K$. Updating to the child's actual weights changes each selected
order statistic by at most $B_E$. Indeed, writing $M'_i$ for the new weights, we have
\[
 \{i:M_i\le s\}\subseteq\{i:M'_i\le s\}
 \subseteq\{i:M_i\le s+B_E\},
\]
so the same rank count bounds each order statistic.

By Lemma~\ref{branches}, two leaves therefore differ entrywise in
their padded maxima by at most $2d(K+B_E)$. Applying $\ell$ preserves
a uniform additive bound, for instance
$C_E=\lceil\log_2(1+\lceil 2d(K+B_E)\rceil)\rceil$:
two positive integer widths differing by at most $a$ have ratio
at most $1+a$ in either direction.

Finally let $U$ be the sum of the column maxima of the aligned
bit lengths. For each retained row $i$, count the positions in each
column where some row has a one and row $i$ has a zero. Summed over
columns this gives $r_i=U-e_i\le dC_E$. All these counters fit in
finite control. Put $r=\min_i r_i$. A selected row needs precisely
$r_i-r$ padding bits. For an unused header requiring a full payload
scan, enumerate the column unions in a fixed order, skipping the
first $r$ marks and drawing once per remaining mark. This consumes
$U-r=\max_i e_i$ bits. Omit unused slots from the minimum. If an unused slot must consume
the full payload, treat it as an out-of-range header.
The number of tracks and the possible permutations of each row are
fixed in advance. A constant number of scans suffices, with no
change to the word length or the success probability in
Lemma~\ref{pad}.

\section{A single trial}

\begin{lemma}\label{trialcost}
Given the prepared query of Proposition~\ref{box}, a trial of Procedure 3, including writing a successful output, costs at most $O_E(L)$ bit operations and uses $O_E(L)$ workspace.
\end{lemma}
\begin{proof}
There are boundedly many fields and each has length $O_E(L)$. The header has bounded length. Reading, storing and splitting the payload needs only a fixed number of scans of the fields. A zero padding check is one scan. Comparing a decoded value with its upper bound takes at most a linear scan of the two representations.

For a surviving proposal $y$ the integer numerators $g'+G'y$ have $O_E(L)$ bits, even before checking their signs. Lemma~\ref{fixedops} bounds the cost of forming each numerator, testing divisibility by $D$, and dividing when exact. The original coordinates are among these results or are recorded as fixed values. There are only $m$ of them. Copying them in binary takes linear time. On failure all temporary strings can be overwritten on the next attempt, so additional trials do not increase the required workspace.
\end{proof}

\section{The bounded case}

\begin{theorem}[Bounded standard form]\label{bounded}
For fixed $E$, on right-hand sides for which $P(h)$ is bounded, emptiness of $F(h)$ is decidable in deterministic $O_E(L)$ bit time. If it is nonempty, an exact uniform output requires expected $O_E(L)$ bit time and $O_E(L)$ space.
\end{theorem}
\begin{proof}
Proposition~\ref{box} supplies the prepared list in the stated deterministic time. If the list is empty the decision is final. Otherwise $F(h)$ is finite and nonempty. Lemma~\ref{pad} applies with $C_0=\eta_E^{-1}$ and $s\le s_E$. Hence Proposition~\ref{success} gives
\[
 \E J\le 2^{d_0+1}s_E/\eta_E .
\]
Multiplying the deterministic per-trial upper bound in Lemma~\ref{trialcost} by this expectation, and adding the preparation cost, proves the time assertion. Proposition~\ref{success} proves almost sure termination and the output probabilities. The storage for the list and one trial is linear.
\end{proof}

The proof establishes uniformity over all admissible right-hand sides for one matrix. For example $b$ may converge after normalization to a face, oscillate between different faces, or stay bounded in all but one component. Neither a limiting shape nor a choice of an asymptotic subsequence enters the bound.

\section{Independent outputs}

Use the same deterministic list and a fresh bit stream for each requested output. For a fixed input the output from each stream is a measurable function of that stream alone. The product law for independent streams therefore gives independent outputs. A single stream can be used in practice. After a finite stopping time of independent fair bits the remaining bits have their original product law, as is seen by conditioning on each possible consumed prefix. Almost sure termination makes the union of these conditioning events have probability one.

For $k$ outputs the deterministic cost occurs once and the expected trial cost is paid $k$ times. The same reasoning applies to the variant in Appendix A. Adding the corresponding expectation for the number of fair bits proves Corollary~\ref{many} once Theorem~\ref{fair} and the extensions below are established.

\section{Where the linear bound could fail}

A literal implementation of proportional sampling using the volumes of the original boxes would form products of integers with $O(L)$ bits. Lemma~\ref{fixedops} does not charge such products as linear work. Rounding the side lengths to powers of two avoids this operation entirely. Likewise one should compare vertex values by clearing a fixed common denominator, rather than by invoking a general rational simplifier whose cost is not accounted for in the model.

There is also a difference between an expected constant number of trials and a constant number of random bits. Each full trial can use $\Theta(L)$ bits. For example a half-full code might use nearly twice the information content if every trial is read in full. The two-sided test in Appendix A addresses this difference.

\chapter{General constraints and formulas}\label{extend}

\section{A bounded witness for feasibility}

We remove the assumption that the real region is bounded. We need to test whether any integer point exists in a potentially unbounded region. The following proof also gives an elementary way to choose a witness bound without computing rays of a cone.

\begin{lemma}[A short description of one solution]\label{small}
For each fixed integer matrix $E$ there is an effectively computable integer $c_E\ge1$ such that, if $Ez=h$ has a nonnegative integral solution, it has one satisfying
\[
 0\le z_i\le B(h)=c_E(1+\|h\|_1)
\]
for every $i$.
\end{lemma}
\begin{proof}
For every dependent subset $J$ of columns choose a nonzero integer relation $v^J$ supported on $J$. To obtain one, solve the homogeneous system over the rationals and clear denominators. Extend by zero off $J$ and orient the sign so that the first nonzero component is positive. Choose $K_0\ge1$ larger than every absolute component in this finite list. If there are no dependent subsets take $K_0=1$.

Among the nonnegative integral solutions choose the lexicographically least $z$. It exists by successively minimizing the first coordinate, the second coordinate among those minimizing the first, and so on. Let $J$ be the coordinates for which $z_i\ge K_0$. If their columns were dependent, $z-v^J$ would still be integral, nonnegative and a solution. Its first changed coordinate would be smaller, contradicting the choice of $z$.

Thus $E_J$ has independent columns. Each remaining coordinate is bounded by $K_0-1$. Write
\[
 E_Jz_J=h-\sum_{i\notin J}E_i z_i ,
\]
where $E_i$ denotes a column. For $J$ nonempty use a fixed rational left inverse of $E_J$. The norm of the right-hand side is bounded by $\|h\|_1$ plus a fixed constant. There are only finitely many possible left inverses in the chosen list. Taking the largest resulting bound, and allowing for the small coordinates and $J=\varnothing$, gives $c_E$.
\end{proof}

The lexicographic solution is an existence device. To use the bound, impose $z_i+s_i=B(h)$ with nonnegative integer slacks. The new system is bounded and has fixed coefficients. Its right-hand side has length $O_E(L)$. The deterministic part of Theorem~\ref{bounded} decides feasibility. This test does not purport to sample a uniform point of an unbounded set.

\section{Recession and the classification problem}

For a system $Ax=b,\ Hx\le h$ on signed integer variables define the fixed cone
\[
 \mathcal C=\{v\in\R^m:Av=0,\ Hv\le0\}.
\]
If a real feasible point exists and $\mathcal C$ contains a nonzero vector, the ray along that vector stays feasible. Conversely if there is a sequence of feasible points whose norms tend to infinity, divide each by its norm and take a convergent subsequence on the unit sphere. Its limit has unit norm, satisfies the homogeneous equalities and satisfies the homogeneous inequalities. Thus a feasible real system is bounded exactly when $\mathcal C=\{0\}$.

A nonzero cone contains a nonzero integer direction. Indeed impose $v_i\ge1$ or $v_i\le-1$ for some coordinate and test the finitely many choices. At least one system is feasible by scaling. A feasible rational system of linear inequalities has a rational solution: eliminate variables by comparing lower and upper bounds, then on back substitution choose a rational endpoint or a rational point in the allowed interval. Clear denominators to obtain an integral direction. This cone test can be performed before any right-hand side is supplied.

\begin{proof}[Proof of Theorem~\ref{main}]
Use nonnegativity as the inequalities defining the fixed cone. If it is trivial, every nonempty relaxation is bounded. Apply Theorem~\ref{bounded}, which also handles the empty relaxation. Otherwise test integer feasibility using Lemma~\ref{small} and the bounded system with complementary slacks. If infeasible, report emptiness. If feasible, add nonnegative multiples of the fixed nonzero integer direction to any feasible integer point. The resulting points are all distinct, so report infinity. Computing the witness bound and forming the bounded instance take $O_A(L)$ operations on bits by Lemma~\ref{fixedops}. This covers every right-hand side.
\end{proof}

\section{Signed variables and inequalities}

\begin{proof}[Proof of Theorem~\ref{ineq}]
In the case of a nontrivial cone, use $x=u-v$ and $Hx+s=h$ with $u,v,s$ nonnegative for feasibility alone. Every integer $x$ has such a signed decomposition, and when it satisfies the inequalities the slack vector is integral and nonnegative. Conversely every feasible triple gives a feasible signed vector. Lemma~\ref{small} and the bounded feasibility test decide whether a triple exists. A nonempty original set is infinite by the integral direction argument.

Suppose now the cone is trivial. Compute the vertices of the real system by solving all full-rank choices of active rows and testing all constraints. The argument of Lemma~\ref{vertices} applies with active inequality rows in place of coordinate rows. A null vector of the active rows can be followed a small distance in either direction since each inactive inequality has strict slack. A bounded nonempty region has a vertex by the successive maximization argument. If the list is empty, report emptiness.

For each coordinate take $\ell_i$ equal to the floor of the minimum over vertices. It is a valid lower bound on all integer points. Form
\[
 z=x-\ell,\qquad s=h-Hx,\qquad
 Az=b-A\ell,\qquad Hz+s=h-H\ell.
\]
The new variables are nonnegative and the integer map is bijective. In particular $x$ determines every entry of $z$ and $s$. The real standard-form system is bounded because it is an affine image of the bounded real feasible set. If the integer points are empty, Theorem~\ref{bounded} detects this. Otherwise applying its uniform sampler and adding $\ell$ to $z$ produces the required law.

All row choices and inverse matrices are fixed. Minima, translations, and all new right-hand sides use $O_{A,H}(L)$ bit operations. The output transformation has the same bound.
\end{proof}

The use of $x=u-v$ in the feasibility step deserves emphasis. Even the integer $x=0$ has representations $(u,v)=(t,t)$ for every $t\ge0$. Bounding both variables introduces a multiplicity depending on $x$. The translation by a lower bound avoids this issue in the part of the proof that generates a point.

\section{Fixed logical conditions}

A Presburger formula may compare integer linear expressions, combine comparisons by Boolean operations, and quantify integer variables. Congruences with fixed positive moduli may also be used. We record the elimination argument to make explicit which constants enter the preprocessing.

\begin{lemma}[Elimination with fixed coefficients]\label{elim}
A fixed Presburger formula in the free variables $(x,t)$ is equivalent to a fixed Boolean combination of integer linear inequalities and congruences with constant moduli in those same free variables.
\end{lemma}
\begin{proof}
It suffices to eliminate one existential variable $y$ from a quantifier-free formula, since a universal quantifier can be expressed by negation and existence. Expand into a finite disjunction of conjunctions. Replace strict inequalities by shifting the integral bound by one. Split disequalities into two inequalities in separate clauses and the negation of a congruence into the other residues. Work on one resulting conjunction.

Collect all inequalities containing $y$ as $a y\le f(x,t)$, moving terms to the other side and retaining zero-coefficient conditions separately. Let $M$ be a common multiple of all the congruence moduli, or one if none occur. Split into $y=M z+r$ with $0\le r<M$. Every congruence then becomes a condition on $(x,t)$ only. The remaining bounds on $z$ are floors of rational upper bounds or ceilings of rational lower bounds with fixed positive denominators.

For each numerator, split into its possible residues modulo its denominator. The residue condition is a linear congruence in $(x,t)$. On a residue choice each floor or ceiling is a rational affine expression with a constant denominator and integer values. An integer $z$ exists exactly when every lower endpoint is at most every upper endpoint. If either list is empty, this condition is vacuous. Clearing positive constant denominators gives integer inequalities. Taking the disjunction of the finitely many choices finishes elimination of $y$. Iteration from the innermost quantifiers proves the assertion.
\end{proof}

All expansions in this proof concern the fixed syntax. They may be extremely large. Their size is independent of the lengths of the actual parameters. For example $\exists y\ (2y=x+t)$ becomes the single congruence $x+t\equiv0\bmod 2$. A term $ty$ with both $t$ and $y$ variable would obstruct the fixed denominator step.

\section{Making the pieces disjoint}

A direct union of lists for overlapping clauses would generally bias the sampler. A point lying in three clauses would acquire three successful codes. Instead record the truth value of every inequality in the quantifier-free formula. For an atom $a\cdot x\le f(t)$ the false case is $-a\cdot x\le-f(t)-1$. Distinct truth vectors give disjoint sets.

Let $D_0$ be a positive common multiple of all moduli in the quantifier-free formula. Fix residues $r$ for every component of $x$ modulo $D_0$ and substitute
\[
 x=D_0 z+r,\qquad z\in\Z^n.
\]
For this residue vector the truth of each congruence can be computed from $t$. Together with the inequality truth vector this decides whether the original formula is satisfied on the whole piece. Keep just the successful choices. Each has fixed inequality coefficients and a right-hand side affine in $t$.

\begin{proof}[Proof of Theorem~\ref{pres}]
Preprocess by Lemma~\ref{elim}. Use the disjoint construction just given. For each of the fixed number of possible pieces, classify it by Theorem~\ref{ineq}. If any is infinite the union is infinite. If all are empty the union is empty. These tests take deterministic linear time since the pieces have right-hand sides of length $O_\varphi(L)$.

In the remaining case collect the prepared boxes for all finite nonempty pieces from the proof of Theorem~\ref{ineq}. For validity, keep the original standard-form sign and integrality tests. Compose the output maps with the inverse translation and $z\mapsto D_0z+r$. Each map is injective on valid tuples, and distinct pieces have disjoint images. Each box has size at most a constant times the number of outputs in its own piece, hence at most a constant times the total number of outputs. Use one common header and payload for the entire list. Lemma~\ref{pad} and Proposition~\ref{success} apply with the largest of finitely many constants. This gives exact uniformity and the expected linear time bound.
\end{proof}

For example, the formula $0\le x\le t$ and $\exists y\ (0\le y\le x)$ has $t+1$ possible outputs for $t\ge0$. Uniform sampling of the pairs and forgetting $y$ would give weight proportional to $x+1$. Eliminating $y$ before constructing the pieces is what makes all $t+1$ outputs equally likely.

\section{An overlapping union}

Consider a different formula, with a single nonnegative parameter $t$,
\[
 0\le x\le t,\qquad
 (\,\exists u\ (x=2u)\,)\ \lor\ (\,\exists v\ (x=3v)\,).
\]
The even numbers and the multiples of three overlap. Sampling from their concatenated lists weights every multiple of six twice. Instead the allowed residues modulo six are $0,2,3,4$. For a residue $a$ use $x=6z+a$ with
\[
 0\le z\le\lfloor(t-a)/6\rfloor.
\]
Discard a residue if its upper bound is negative. The four possible intervals are disjoint in output space even though they can overlap in the parameter $z$.

At $t=10$ the points are $0,2,3,4,6,8,9,10$. Every residue class used here contributes two points. At $t=12$ only the class of zero has gained a point. Keeping the old class probabilities would then be incorrect. The common code automatically adjusts the mass assigned to each class. The modulus stays fixed throughout this change of input.

\chapter{Totally unimodular systems}\label{tu}

\section{Rounding inside a feasible slice}

A matrix is totally unimodular if every square minor is $0$, $1$ or $-1$. The standard integrality theorem for these matrices is particularly useful with integer bounds on individual coordinates \cite{Schrijver}. We give the exact form needed here.

\begin{lemma}\label{round}
Suppose $E$ is totally unimodular, $h$ is integral and $P(h)$ is nonempty and bounded. For any real point $x\in P(h)$ and any coordinate subset $S$ there is an integer point $z\in P(h)$ with
\[
 \lfloor x_j\rfloor\le z_j\le\lceil x_j\rceil
 \qquad(j\in S).
\]
\end{lemma}
\begin{proof}
Intersect the region with the displayed bounds. It remains nonempty because it contains $x$, and boundedness is inherited. At a vertex select $m$ linearly independent active equations. Their coefficient rows are rows of $E$ and signed coordinate rows. Expanding along coordinate rows reduces the determinant up to sign to a minor of $E$ or to the determinant of the empty matrix. Since the selected matrix is nonsingular the determinant is $1$ or $-1$. The right-hand side is integral, so the vertex is integral by Cramer's rule.
\end{proof}

\section{Counting nearby points}

\begin{theorem}[A single box]\label{single}
Suppose $E$ is a fixed totally unimodular matrix with $m$ columns and $d=m-\operatorname{rank}E>0$. If $P(h)$ is nonempty and bounded and $h$ is integral, Procedure 1 alone supplies an outer integer box whose valid fraction is at least
\[
 (6md)^{-d}.
\]
Rounding every side size up to a power of two gives valid fraction at least $(12md)^{-d}$. No thin-coordinate splits are required.
\end{theorem}

\begin{proof}
Use independent rows of $E$. The columns outside $S$ form a square nonsingular matrix on these rows. Indeed a dependence supported there would give a nonzero kernel vector vanishing on $S$. Its determinant is therefore $\pm1$. Solving for the complementary columns, Cramer's rule writes the variable coefficients as signed minors divided by this determinant. Hence $|C_{ij}|\le1$. On selected rows the coefficients are identity entries. We may take $C_*=d$ and $\delta=1/(2md)$.

Every maximum $M_j$ is integral by the vertex argument in Lemma~\ref{round}. In each inner interval of length $2\delta M_j$ place a grid starting at the left endpoint and proceeding in steps of three. There are
\[
 q_j=1+\lfloor 2\delta M_j/3\rfloor
 \ge \max(1,2\delta M_j/3)
 \ge \delta(M_j+1)/3
\]
positions. The last inequality follows from $2M_j\ge M_j+1$ when $M_j\ge1$ and from $q_j=1$ when $M_j=0$.

Take the Cartesian product of these grids. Each grid point is in the inner box so has a real feasible reconstruction by Lemma~\ref{inner}. Apply Lemma~\ref{round} on its selected coordinates. Each selected value changes by less than one. Distinct grid points differ by at least three in some coordinate, so no integer point can serve as the rounded image of two different grid points. Thus the integer fiber contains at least $\prod_j q_j$ points. Dividing by $\prod_j(M_j+1)$ gives $(\delta/3)^d$. The expansion to binary fields increases the number of tuples by at most $2^d$, proving the second estimate.
\end{proof}

The grid is used only to prove a bound. In particular a sampler need not find a rounding of any particular real point. For $d=0$ the unique feasible solution is integral. An empty relaxation is detected before either case.

\section{A tree for transportation tables}

\begin{proof}[Proof of Corollary~\ref{tree}]
Change the signs of the column-sum equations. The resulting matrix is a directed incidence matrix. For any square submatrix, a column with at most one nonzero entry allows expansion and induction on size. If every column has two nonzero entries, they are opposite in sign and the rows sum to zero. This proves total unimodularity. The complete bipartite graph is connected and a spanning tree has $r+c-1$ independent columns, by successive removal of leaves. All incidence columns have zero sum, so the rank is exactly $r+c-1$.

For a complete table the bound $x_{ij}\le\min(a_i,b_j)$ is attained. Place this minimum in the cell. At least one incident margin is now exhausted. Remove exhausted vertices and fill the remaining complete table by repeating the same operation. The remaining totals agree throughout. This proves feasibility and the claimed maxima, including zero margins.

Fix a maximum-weight spanning tree $T$. Its complementary edges give free coordinates. Once they are specified, subtract their contributions from the prescribed balances. At each tree leaf the incident edge is forced. Removing it and updating its neighbor leaves the final vertex consistent because the signed total balance is zero. Every integral assignment therefore yields integral tree values, possibly negative.

Vary one non-tree edge $e$ by one unit. The compensating changes lie on the unique cycle created by inserting $e$ into $T$, alternating in sign. This follows by checking the balance at each cycle vertex and invoking uniqueness on the tree. Hence a tree edge $f$ depends on $e$ only when $f$ belongs to this cycle. In that case $M_e\le M_f$ because otherwise replacing $f$ by $e$ would increase the tree weight.

This is precisely the order property of Lemma~\ref{order}. The proof of Theorem~\ref{single} consequently applies to this choice of coordinates. Uniform independent off-tree values give each feasible table one proposal with the same probability. Conditioning on success proves uniformity.
\end{proof}

\section{Capacities and missing arcs}

On a fixed directed graph the incidence matrix $B$ has the same minor property. The matrix for complementary capacity slacks is
\[
 \begin{pmatrix} B&0\\ I&I\end{pmatrix}.
\]
Expand any square minor along its slack columns, then along any remaining rows of the lower identity block. Every surviving determinant is, up to sign, a minor of $B$ or equals one in absolute value. This proves the claim on network flows in Chapter 5. With capacities or missing arcs the simple incident-margin formula for a maximum can fail. Procedure 1 computes the true maxima instead.

\chapter{Lower bounds and optimality}

\section{Entropy of a stopping rule}

\begin{lemma}\label{entropy}
Every algorithm using independent fair bits to produce a uniform output on a fixed finite nonempty set $F$ has expected bit consumption at least $\log_2|F|$, provided it halts almost surely and has no other source of randomness.
\end{lemma}
\begin{proof}
Fix the input. The stopping prefixes form a prefix-free set. A prefix $w$ at which the algorithm stops has probability $2^{-|w|}$. Its output is determined by $w$. For each $x\in F$ all leaves producing $x$ have total mass $1/|F|$. In particular each such leaf has probability at most $1/|F|$, so $|w|\ge\log_2|F|$. Taking the expectation proves the claim, even if the expected length is infinite.
\end{proof}

For a nonuniform law the same argument bounds the length at each leaf by the negative logarithm of the probability of its output. Averaging yields the usual entropy lower bound. The uniform case also shows why a precomputed deterministic table cannot replace the randomness needed for an independent draw.

\section{Dilation families}

\begin{proposition}\label{dilate}
Let $P=\{x\ge0:Ax=b_0\}$ be a bounded nonempty rational polytope of affine dimension $d>0$. Along positive integers $n$ for which $nP$ contains an integer point,
\[
 |nP\cap\Z^m|=\Theta_P(n^d).
\]
\end{proposition}
\begin{proof}
The linear space $V$ parallel to the affine hull is rational, since it is spanned by differences of rational vertices. Select $d$ coordinate functions giving an injection on $V$. Each corresponding entry on $nP$ is bounded by a constant times $n$, so there are $O_P(n^d)$ possible integer tuples.

For the lower bound choose a relative interior point $p$ and $\rho>0$ such that the ball about $p$ in the affine hull of radius $\rho$ lies in $P$. Choose $d$ independent integer vectors $v_i$ spanning $V$ over the reals by clearing denominators. They need not generate the entire integer lattice. For an admissible $n$ take any $z\in nP\cap\Z^m$. Write $np-z=\sum_i a_i v_i$ and round the $a_i$ to nearest integers. The resulting point
\[
 z'=z+\sum_i\lfloor a_i+1/2\rfloor v_i
\]
is integral and within $C=\frac12\sum_i\|v_i\|_2$ of $np$. For large $n$ every $z'+\sum_i t_i v_i$ with integers $|t_i|\le \rho n/(4C)$ lies in the relative ball of radius $\rho n$ about $np$. Independence gives distinct points. There are $\Omega_P(n^d)$ such choices. Finitely many smaller admissible $n$ can be absorbed in the constants.
\end{proof}

Taking $b=nb_0$ on this sequence, the input length is $\Theta(\log(n+2))$ because a positive-dimensional bounded nonnegative slice cannot have $b_0=0$. Lemma~\ref{entropy} now gives the lower bound $d\log_2 n-O_P(1)$. Theorem~\ref{main} gives matching order for bit time. Theorem~\ref{fair} gives an additive-constant match for randomness. The argument concerns a growing family and does not claim a positive lower bound of this size on every query.

\appendix
\chapter{Fair bits and two-sided tests}\label{prefix}

We prove Theorem~\ref{fair}. The main issue is that redrawing a whole rejected word may cost a constant fraction of the output entropy. We want the expected loss on rejections to be bounded even for arbitrarily long words. At the same time, inspecting an accepted word after every bit using full-length arithmetic could take quadratic time. The following construction treats both outcomes symmetrically until the decision is known.

\section{Why the residue must be handled first}

Consider the fiber
\[
 2x_1=3x_2,\qquad x_1+x_2+x_3=N,\qquad
 N=5\cdot 2^{k-1}-1,\quad k\ge2 .
\]
The integer points are $(3z,2z,N-5z)$, where $0\le z<2^{k-1}$. The real maximum of $x_2$ is $2N/5$, whose floor is $2^k-1$. Thus proposing $x_2$ by a $k$-bit word is natural. It is admissible exactly when even. No proper most-significant-bit prefix distinguishes an odd word from its even neighbor. Reading the full field on every trial costs $2k$ bits in expectation, although the entropy is $k-1$ bits.

Instead specify the parity first by the map $x_2=2z$. Drawing the $k-1$ bits of $z$ is sufficient. This example explains the first step below. When only linear inequalities remain, a prefix that never settles until the last bit is a low-probability event under the proposal.

\section{Normalizing the code}

Start with the list from Proposition~\ref{box}. In each box split the free variables according to the admissible residues of Lemma~\ref{res}. For one such residue write
\[
 y=r+Dz,\qquad
 0\le z_j\le\left\lfloor\frac{w_j-1-r_j}{D}\right\rfloor .
\]
Drop an interval product with a negative upper bound. In this step it is harmless to retain a nonempty rectangle with no valid completions, because the entire original list is already known to produce at least one output. Finitely many new boxes replace each old one. Every new rectangle contains at most as many tuples as the old box and each old valid tuple is in exactly one new rectangle. The new reconstruction is integral everywhere on the integer domain.

Apply the header construction of Lemma~\ref{pad} to this list. The maximum size bound remains valid and the number of boxes has increased by a fixed factor at most. In particular there is a constant $C_1$ depending only on the fixed data such that
\[
 q\le\log_2|F|+C_1,\qquad p=|F|2^{-q}\ge 2^{-C_1}.
\]
This holds even if some headers can never result in success.

After the header and required zeroes, each coordinate $W_j$ is a $k_j$-bit field. All remaining tests, including those for exceeding the unpadded ranges, have the form
\[
 a\cdot W\le b .
\]
There is a bounded number of tests, and each coefficient row $a$ is integral and from a finite list. The thresholds $b$ are query dependent with $O(L)$ bits. These properties also hold after applying the transformations of Chapter~\ref{extend}: keep the validity tests on the underlying standard-form variables, and perform the final affine output conversion only on success.

\section{The two decisions}

We may imagine a full random word waiting to be read. Reveal the header and check the padding one bit at a time, abandoning the word at the first forbidden one. If the fields are reached, their contents are still independent uniform integers on the padded intervals.

Read in rounds. After round $r$ the first $\min(r,k_j)$ bits of each field have been read. If their integer value is $v_j$, put $l_j=(k_j-r)_+$ and let
\[
 L_j=v_j2^{l_j},\qquad U_j=(v_j+1)2^{l_j}-1 .
\]
The interval $[L_j,U_j]$ contains exactly the integer completions of that field. At round zero use $v_j=0$. For a row $a$ set
\[
 m_a=\sum_{a_j>0}a_jL_j+\sum_{a_j<0}a_jU_j,\qquad
 M_a=\sum_{a_j>0}a_jU_j+\sum_{a_j<0}a_jL_j .
\]
These are the exact extrema over the product of completion intervals.

\begin{steps}{Procedure 4. Refine a prefix}
\item Read the header. Reject an unused header. Read prescribed padding until it ends or the first one causes rejection.
\item Initialize the intervals and set $r=0$. Evaluate the row extrema.
\item If some $m_a>b$, reject this trial.
\item If all $M_a\le b$, fill every remaining field with fresh fair bits and decode immediately. Perform no more row tests.
\item Otherwise read one bit of each unfinished field, increment $r$, recompute the extrema and return to Step 3.
\end{steps}

Once all coordinates have been read, each pair of extrema agrees, so one of the two decisions must apply. There may be no common feasible completion even when each inequality separately has a feasible completion. The procedure may continue in that situation. Its decisions are still correct. A rejected prefix has no valid completion, and a prefix accepted for completion has only valid completions.

\section{Probability of needing another comparison}

\begin{lemma}[Unresolved row]\label{boundary}
For a fixed nonzero row $a$ on a product of independent uniform binary fields, let $U_a(r)$ be the event that $m_a\le b<M_a$ at round $r$ of the imagined full word. If there are $d$ fields and $R$ is the ratio of the largest to smallest nonzero absolute coefficient, then
\[
 \Pr(U_a(r))\le (2d+R)2^{-r}.
\]
The bound is uniform in the field lengths and threshold.
\end{lemma}

\begin{proof}
Let $B=\max_j |a_j|2^{k_j}$ and choose $j_*$ attaining it. The interval of possible row values has width
\[
 M_a-m_a=\sum_{j:k_j>r}|a_j|(2^{k_j-r}-1)
              \le d B\,2^{-r}=:\Delta_r .
\]
If the interval straddles the threshold, its actual value on the full word satisfies $|a\cdot W-b|\le\Delta_r$. This inclusion holds on both sides of the boundary. In particular it covers words that will ultimately pass.

Condition on all coordinates except $W_{j_*}$, without conditioning on their prefixes being unresolved. The latter qualification matters because the proof uses the original product law. The displayed slab restricts $W_{j_*}$ to an interval of length at most $2\Delta_r/|a_{j_*}|$. Its conditional probability is at most
\[
 \frac{2\Delta_r/|a_{j_*}|+1}{2^{k_{j_*}}}
 \le 2d\,2^{-r}+2^{-k_{j_*}}.
\]
If there is no unfinished coordinate with nonzero coefficient, the event is empty. Otherwise pick such a coordinate $j$. Maximality of $B$ gives
\[
 2^{k_{j_*}}\ge \frac{|a_j|}{|a_{j_*}|}2^{k_j}
                 \ge R^{-1} 2^{k_j}> R^{-1}2^r.
\]
Substitution proves the estimate. This last step accounts for the extra integer at the edge of a short interval. It also allows the maximizing field to have finished earlier than another field.
\end{proof}

\begin{corollary}\label{rounds}
Conditional on reaching a given box's coordinate fields, the expected number of rounds of refinement is bounded by a constant depending only on the fixed structure.
\end{corollary}
\begin{proof}
Ignore identically zero rows after the initial comparison. If another round is needed, every minimum passes, while at least one maximum fails. Thus some row is unresolved. The event is contained in the union of $U_a(r)$ over the fixed list of rows. Lemma~\ref{boundary} gives probability at most $\min(1,C_2 2^{-r})$. Summing this bound for $r\ge0$ proves the claim.
\end{proof}

A bound only on ultimately rejected words would suffice for a bound on wasted fair bits. It would leave open the number of comparisons on accepted words. The use of the two-sided slab in Lemma~\ref{boundary} is what controls that second cost.

\section{Time and randomness together}

\begin{proof}[Proof of Theorem~\ref{fair}]
The residue refinement uses a fixed number of maps and divisions by constants, so all the preparation still costs $O(L)$ bit operations. Within a trial the header has bounded size. Reading the zero padding costs at most $q$ bit operations. The probability of needing to inspect its $(j+1)$st bit is at most $2^{-j}$, so its expected number of bits read is at most two.

After reaching the coordinate fields, initializing the intervals costs $O(L)$. For each round one can recompute every endpoint and every row extremum from scratch in $O(L)$ bit operations. This bound includes reading the prefix, shifting by at most $O(L)$ positions, comparing with the threshold, and adding fixed multiples. By Corollary~\ref{rounds} the expected number of such evaluations is bounded. On a successful trial the final filling and reconstruction take $O(L)$ more operations. Each trial therefore has expected cost $O(L)$.

For clarity, let $T$ be the trial cost and $T_{\rm all}$ the total cost after preparation. Reaching trial $j$ depends only on earlier trials. Thus
\[
 \E T_{\rm all}
 =\sum_{j\ge1}(1-p)^{j-1}\E T
 =\E T/p=O(L).
\]
Independence between the cost of a trial and its own outcome is unnecessary.

Let $B_1$ be the bits used in one trial. When the trial succeeds all $q$ bits have been read, including those used to complete a certified box. When it fails there is no completion step. Its bits comprise the header, any inspected padding, and at most $d_0$ bits per refinement round. Consequently
\[
 \E[B_1\,\mathbf 1_{\rm failure}]=O(1).
\]
Summing independent restarts as before gives
\[
 \E B_{\rm all}=\frac{pq+\E[B_1\,\mathbf 1_{\rm failure}]}p
             =q+O(1)=\log_2|F|+O(1).
\]
Finally, every early rejection removes only invalid words. Filling the remaining fields uniformly gives the same word probabilities as sampling all bits in advance. Lemma~\ref{pad} proves the output law. The independent-stream argument at the end of Chapter 12 proves Corollary~\ref{many}.
\end{proof}

\chapter{Worked arithmetic examples}

\section{A thin section that has no integer point}

For the five-point histogram at $(N,S,T)=(10,20,41)$ the real vector
\[
 (0,1/2,9,1/2,0)
\]
has the required moments. To understand the actual relation among the three moments, first allow signed counts. On support $0,1,2$ the last count would have to be $(T-S)/2$. Thus the integer obstruction for the signed equations on the larger support is $T\equiv S\pmod2$, necessary because $i^2-i$ is even and sufficient by solving on these three columns.

For the present triple, $T-S=21$ is odd. The parity obstruction already excludes an integer solution. To see a genuine obstruction beyond parity, take instead $(N,S,T)=(10,1,3)$. A feasible real vector is $(29/3,0,0,1/3,0)$. The signed vector $(10,-1,1,0,0)$ is integral and has the same moments. Yet any nonnegative integer vector with first moment one consists of a single unit at one and the remaining observations at zero. Its second moment must be one. Consequently the required integer fiber is empty.

These examples separate the real feasibility test, the unrestricted lattice test and the nonnegative integer test. A branch that fixes $x_3$ at zero in the second example has removed one source of fractional mass. Continuing to fix short coordinates eventually exposes the contradiction. The proof of Proposition~\ref{box} guarantees detection irrespective of tie breaking.

\section{One equation with fixed positive coefficients}

Divide the coefficients and total by their greatest common divisor after checking divisibility of the total. With the reduced list $a_1,\ldots,a_m$ the gcd is one. A negative total is impossible. For $m=1$ the reduced coefficient equals one. Assume $m\ge2$, put $D=a_m$ and $S=\sum_{i<m}a_i$.

For $0\le b\le 2DS$ precompute the finite solution lists or completion counts. For $b>2DS$ propose independently
\[
 0\le x_i\le\lfloor b/a_i\rfloor\quad (i<m)
\]
and accept if the remainder $b-\sum_{i<m}a_i x_i$ is a nonnegative multiple of $D$. Set $x_m$ to its quotient. Each legal multiplicity vector has one proposal.

To bound acceptance, the gcd condition supplies residues $0\le r_i<D$ with $\sum_{i<m}a_i r_i\equiv b\pmod D$. This follows by multiplying a B\'{e}zout identity by $b$ and reducing the first $m-1$ coefficients modulo $D$. For every choice
\[
 x_i=r_i+D z_i,\qquad
 0\le z_i\le\left\lfloor\frac{b}{2DS}\right\rfloor
\]
the sum of the first $m-1$ contributions is at most $(D-1)S+b/2<b$. All these choices therefore work. The number of such proposals is at least $(b/(2DS))^{m-1}$, whereas the whole box has at most $(b+1)^{m-1}$ points. The fraction is bounded below by a positive constant depending only on the list.

\section{One query with several residues}

For $2x_1+3x_2+5x_3=17$ choose $x_1,x_2$ free. Their ranges have sizes nine and six. The possible remainders for the third coordinate are $0,5,10,15$. The corresponding sums $2x_1+3x_2$ are $17,12,7,2$. There are respectively three, three, one and one nonnegative representations. The raw acceptance probability is $8/54$. With binary fields of four and three bits the probability falls to $8/128$.

The same eight points have entropy three bits. This small example illustrates the distinct costs of congruences, padding and actual randomness. The additive constant in Appendix A need not be small for such queries. For small totals an explicit table of multiplicities can be more convenient.

\section{Checking the eight completions}

The small example permits a direct comparison of three possible proposal laws. Grouping by $x_3$ gives the full list below.

\tab{\begin{tabular}{@{}ccl@{}}
\toprule
$x_3$ & $17-5x_3$ & Permitted $(x_1,x_2)$\\\midrule
0&17&$(7,1),(4,3),(1,5)$\\
1&12&$(6,0),(3,2),(0,4)$\\
2&7&$(2,1)$\\
3&2&$(1,0)$\\
\bottomrule\end{tabular}}{All solutions at total 17. The last two rows together account for a quarter of the correct probability mass.}

Choosing one row uniformly and then choosing a pair in it gives probability $1/4$ to $(1,0,3)$ and $1/12$ to $(7,1,0)$. Choosing a row and a slot uniformly from four rows of four slots each, and restarting both choices on an empty slot, instead gives each solution one of sixteen proposals. In this case that scheme uses exactly half its proposals. The original construction with 128 words is less economical, but can be prepared directly from coordinate bounds. Building an explicit list of the pairs in the last column would defeat the purpose for large $b$.

\chapter{Implementation and reproducibility}

\section{Exact arithmetic conventions}

Store each inverse map with one positive denominator. A vertex test evaluates all numerator entries, tests their signs, and checks any unused equations after multiplying the right-hand side by that denominator. To compare rational maxima with fixed denominators $D_1,D_2$, multiply the first numerator by $D_2$ and the second by $D_1$. This uses fixed multipliers. To test the short-coordinate threshold compare the numerator directly with its denominator times $K$.

In a residue box, shift each interval to begin at zero before assigning fields. When decoding, undo the shift and residue substitution before applying the reconstruction. Signed remainder conventions differ between programming languages. The proofs use $a=D\lfloor a/D\rfloor+r$ with $0\le r<D$ even for negative $a$.

\section{Program and data index}

The accompanying directory \texttt{anc/experiments} contains one folder per experiment. Each supplies \texttt{experiment.py} and the recorded \texttt{results.json}. Running the program with Python 3 in a copy of the directory regenerates the data file. These examples use the Python standard library.

\tab{\begin{tabular}{@{}lp{.65\linewidth}@{}}
\toprule
Folder & Purpose\\\midrule
\texttt{tables} & Fixed and adaptive trees, exact counts and attempt timings.\\
\texttt{layers} & Two-layer reconstruction with caps and binary padding.\\
\texttt{moments} & Rational vertices, fixed pivots and enumeration of histograms.\\
\texttt{arrays} & Exhaustion of the eight cells and sampling of the parity parameter.\\
\texttt{prefix} & Exhaustive comparison of prefix decisions with full-word tests.\\
\texttt{coins} & Box rejection and a suffix-count rank decoder.\\
\bottomrule\end{tabular}}{The programs exercise different parts of the construction. Only the mathematical algorithms assume a source of independent fair bits.}

For the additional prefix check we enumerated all completions in six test boxes, using 64, 8192, 512, 32, 16 and one full words respectively. The corresponding numbers passing the complete linear tests were 36, 1216, 249, 4, 0 and one. All early decisions agreed with the complete tests. The same program compares both codings of the 511-point example in Chapter 4, including every candidate with an invalid header.

The recorded table timings use Python 3.15.2 on an arm64 Mac. Timings are machine dependent. For the table experiment each configuration uses 100,000 proposals. The draw estimate is the cost of an attempt divided by the exact acceptance probability. For the two-layer experiment enumeration checks all the candidate tuples and an additional row-based enumeration checks the two smallest scales. The files include the dimensions and the trial counts so that probabilities can be recalculated independently of the reported times.

\section{Testing a new application}

Three tests catch different mistakes. First, enumerate very small fibers and compare the set of successful codes with the exact solution list, retaining multiplicities. Equality as sets alone will not detect duplicate codes. Second, include a right-hand side with no real solution and a different one with real solutions but no integral point. Third, permute output coordinates and verify that solution counts are unchanged. The actual proposal sizes can change with the tie-breaking rule.

When testing the prefix procedure, enumerate full words for a small prepared list. For every certified prefix check all suffixes against the original validity test. At a passing prefix every suffix must work. At a rejected prefix none may work. This test also detects a mistaken implementation that stops drawing bits on acceptance and returns only one preferred completion.

\chapter{Dependence on the fixed matrix}

\section{Replacing the common denominator}

Let $E$ have $m$ columns and rank $r$. Define $\Delta$ to be the largest absolute determinant of a square submatrix of any order, with the empty determinant included. Set $d_0=m-r$. The common denominator in Chapter 10 simplified the proof. A smaller threshold is available for the basic sampler by working separately at each node.

After substituting fixed coordinates, retain independent rows and verify the remaining equations for consistency. Call the reduced matrix $G$. Let $S$ be the selected free coordinates and let $B$ consist of the complementary columns. The kernel argument in Chapter 14 gives nonsingularity without using total unimodularity. Put $q_B=|\det B|$. All complementary coordinates are recovered from
\[
 Bx_T=g-G_Sy.
\]
Their common denominator can be taken to be $q_B\le\Delta$. By replacing one column in Cramer's rule we obtain $|C_{ij}|\le\Delta/q_B$ on the recovered rows. On the selected rows the coefficients are identity entries, also bounded by $\Delta/q_B$.

The active dimension $d$ is at most $d_0$. For $d>0$ choose $C_*=d\Delta/q_B$, so that $\delta=q_B/(2md\Delta)$. The threshold of Chapter 10 becomes $2md\Delta$. Using $K=2m\max(1,d_0)\Delta$ at all nodes is therefore sufficient. This avoids forming a least common multiple across unrelated bases.

\section{One conservative bound}

With this threshold, a positive-dimensional leaf has valid fraction at least
\[
 \left(\frac{\delta}{2q_B}\right)^d
   =(4md\Delta)^{-d}.
\]
For $d_0>0$ this is at least $(4md_0\Delta)^{-d_0}$. Singleton leaves have valid fraction one. The compact layout in Proposition~\ref{compact} gives a whole-trial success bound
\[
 p\ge 2^{-d_0-1}(4md_0\Delta)^{-d_0}.
\]
This is a bound for the basic algorithm with the stated nodewise thresholds and compact layout. Appendix A uses a different layout. The tree can still have up to $K^{d_0}$ terminal nodes and the preparation cost can dominate a single draw.

The bound indicates why a theorem with a constant depending on $E$ does not automatically give a useful performance guarantee as dimensions grow. Even with $\Delta=1$ the displayed expression deteriorates rapidly. For a fixed small system it may be preferable to compute a sharper ratio on its particular boxes or to exploit a special parametrization, as in the replicated design example.

\cleardoublepage
\phantomsection

\end{document}